\documentclass[a4paper,11pt]{article}
\usepackage[margin=28mm,headheight=14pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathrsfs,mathtools,microtype,enumitem}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{HTML}{153E57}
\usepackage[allcolors=ink,colorlinks,pdfauthor={Sohail Farhangi},pdftitle={Multipliers and disjointness from light mixing}]{hyperref}
\newcommand{\HH}{\mathcal H}
\newcommand{\HC}{\overline{\mathcal H}}
\newcommand{\HF}{\mathscr H}
\newcommand{\BB}{\mathscr B}
\newcommand{\CC}{\mathcal C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\TT}{\mathbb T}
\newcommand{\ind}{\mathbf 1}
\newcommand{\wot}{\mathrm{WOT}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\bits}{\mathbb Z/2\mathbb Z}
\newcommand{\supp}{\operatorname{supp}}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{theorem}[proposition]{Theorem}
\newtheorem{lemma}[proposition]{Lemma}

\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.3em,itemsep=2pt,topsep=4pt}
\hypersetup{bookmarksdepth=3}
\allowdisplaybreaks[1]
\newtheorem{corollary}[proposition]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[proposition]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathcal{PR}}
\newcommand{\UU}{\mathcal U}
\newcommand{\DD}{\mathscr D}
\newcommand{\EE}{\mathbb E}
\newcommand{\RR}{\mathbb R}
\newcommand{\NN}{\mathbb N}
\newcommand{\LM}{\mathsf{LM}}
\newcommand{\SM}{\mathsf{SM}}
\newcommand{\MM}{\mathsf{MM}}

\newcommand{\mk}{M(\{Z\}^{\perp})}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Ch}{\operatorname{Char}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-2em}\bfseries Multipliers and disjointness from light mixing}
\author{Sohail Farhangi {\normalsize (submitting contributor)}\\[3pt]
        {\normalsize 100\% AI generated}\\[4pt]
        {\small Beijing Institute of Mathematical Sciences and Applications}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
For probability-preserving actions of countably infinite abelian groups we introduce a factor generated by the supports of weak limits of translates of indicator functions.
It is trivial precisely for lightly mixing systems and is itself support-generated.
If two factors are independent and one is lightly mixing, adjoining the support factor to the other preserves independence.
Writing $\mathsf{LM}$ for light mixing, we obtain a characteristic class of multipliers of $\mathsf{LM}^{\perp}$ whose disjoint complement is exactly $\mathsf{LM}$.
We also answer a question of Farhangi, Moreira and Zelada by showing that no prescribed family of ultrafilters characterizes light mixing by convergence to the projection onto constants.
\end{abstract}
\begingroup\small
\endgroup
\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}

Let $T$ be an invertible probability-preserving transformation of $(X,\BB,\mu)$.
Suppose that $A$ and $B$ are sets of positive measure for which
\[
                   \mu(T^{n_j}A\cap B)\longrightarrow 0
                    \qquad(n_j\longrightarrow\infty).
\]
Such a pair witnesses the failure of light mixing.
We will use all such failures of light mixing to construct a canonical factor of $T$ and to identify a class of systems dual to light mixing in the sense of Furstenberg disjointness.

\subsection{Mixing and disjointness}
Two systems are \emph{disjoint}, written $X\perp Y$, if their only invariant joining is the product measure.
The concept goes back to Furstenberg \cite{fur}.
A common nontrivial factor obstructs disjointness, since we can join the systems relatively independently over that factor.
The converse fails in general.
Nevertheless, for several fundamental classes of systems, the absence of common factors with every member of the class suffices for disjointness from the whole class.

Write $\mathcal A^\perp$ for the systems disjoint from every member of $\mathcal A$.
Ergodicity, weak mixing and mild mixing are characterized by disjointness from identity systems, rotations on compact abelian groups and rigid systems, respectively.
Here rigidity means that $f\circ T^{n_j}\to f$ in $L^2$ along a single sequence tending to infinity for all $f\in L^2$.
Mild mixing is equivalent to the absence of nontrivial rigid factors.
See \cite{fur,fw,sw,glasner,fmz} for these characterizations and their history.

For strong mixing the corresponding problem was resolved by Parreau \cite{par}.
Every system which fails to be strongly mixing has a nontrivial factor disjoint from all strongly mixing systems.
To see which factor is relevant, let $\mathcal W_\infty(T)$ consist of the weak operator limits of $U_T^{n_j}$ along $|n_j|\to\infty$, where $U_T f=f\circ T$.
Strong mixing means that all these limits are the projection onto the constants.
Farhangi, Moreira and Zelada \cite{fmz} study the factor
\[
             \mathscr G_T=\sigma(Pf:P\in\mathcal W_\infty(T),\ f\in L^2(X)).
\]
They call systems with $\mathscr G_T=\BB$ \emph{$\ZZ^*$-generated} and denote their class by $\mathcal G_{\ZZ^*}$ \cite[Definition~1]{fmz}.
Their results also describe dual classes for several weaker forms of mixing by prescribing the ultrafilters along which the same operator identity must hold.

The purpose of this paper is to extend this analysis to \emph{light mixing}.
The defining condition is
\begin{equation}\label{eq:LMintro}
       \liminf_{n\to\infty}\mu(T^n A\cap B)>0
       \quad\text{whenever }\mu(A)\mu(B)>0.
\end{equation}
Walters \cite{wal} studied this property under the name \emph{intermixing}.
Blum, Christiansen and Quiring \cite{bcq} related it to the requirement that the translates of each positive-measure set along any infinite sequence of distinct times cover the space modulo null sets.
This formulation is known as \emph{sweeping out} or \emph{sequence mixing} \cite{fried,adams}.
King \cite{king} proved closure under countable products and inverse limits.
Partial mixing imposes a common lower bound $c\mu(A)\mu(B)$ in \eqref{eq:LMintro} for some $c>0$.
Light mixing is strictly weaker than partial mixing, even in rank one \cite{bcq,fk}, and strictly stronger than mild mixing.
The classical Chacon transformation witnesses the latter distinction.
Adams \cite{adams} showed that checking light mixing on a dense algebra need not suffice.

\subsection{The support factor}
The operator form of \eqref{eq:LMintro} says that $P\ind_A$ is strictly positive almost everywhere whenever $P\in\mathcal W_\infty(T)$ and $\mu(A)>0$.
This suggests retaining the measurable supports of these functions.
Define
\[
       \HF_T=\sigma\bigl(\{P\ind_A>0\}:P\in\mathcal W_\infty(T),\ A\in\BB\bigr).
\]
We call this the \emph{support factor} and call $T$ \emph{support-generated} if $\HF_T=\BB$.
For example, a weak limit $(I+U_T)/2$ gives the sets $A\cup T^{-1}A$.
If $A$ is disjoint from $T^2A$, intersecting this union with its translate by $T$ recovers $A$.
This elementary example illustrates how much information can be retained by supports alone.

Let $\HH$ be the class of support-generated systems, and let $\HC$ consist of their factors.
Since each set $\{P\ind_A>0\}$ is $\mathscr G_T$-measurable, we have $\HF_T\subseteq\mathscr G_T$ and hence $\HH\subseteq\mathcal G_{\ZZ^*}$.

A class is \emph{characteristic} if it is closed under factors and countable joinings \cite{kklr}.
For a class $\mathcal D$, a \emph{multiplier} of $\mathcal D$ is a system whose every joining with any member of $\mathcal D$ belongs to $\mathcal D$.
We denote the multiplier class by $M(\mathcal D)$.
The study of multipliers gives a way to address the difficulty that disjointness from two systems separately need not imply disjointness from their joinings.
For earlier results see \cite{gm,lp,bgr,kklr,fmz}.
We allow nonergodic systems and arbitrary invariant joinings throughout.

Denote the classes of strongly, lightly and mildly mixing systems by $\SM,\LM,\MM$, respectively.
The following statements are formulated here for transformations.
The proofs of Theorems~A and B apply to all countably infinite abelian groups.
\begin{mainthm}\label{A}
The support factor is the largest support-generated factor.
It is trivial if and only if the system is lightly mixing.
The class $\HH$ is closed under countable joinings, $\HC$ is characteristic, and
\[
       \LM=\HH^\perp=\HC^\perp,\qquad
       \HC\subseteq\bigcap_{Z\in\LM} M(\{Z\}^\perp)
           \subseteq M(\LM^\perp).
\]
\end{mainthm}

The central assertion of the proof is relative.
If $Y$ and $Z$ are independent factors of a system $\Omega$ and $Z$ is lightly mixing, then $Y\vee\HF_\Omega$ is still independent of $Z$.
For strong mixing, the restriction of a limiting operator to $Z$ is already the projection onto constants.
For light mixing we construct an auxiliary operator with this restriction which has exactly the same support sets as the original operator.
The construction combines a change of density on a self-joining with repeated conditional sampling.
It is here that the argument departs from the range-based method of \cite{par,fmz}.

\subsection{Why a different factor is needed}
For a free ultrafilter $p$ on $\ZZ$ let $P_T^p=p\text{-}\lim_n U_T^n$ in the weak operator topology.
Given $\UU\subseteq\ZZ^*$, a system is $\UU$-mixing in the terminology of \cite{fmz} if $P_T^p$ is the projection onto constants for all $p\in\UU$.
The following theorem gives a negative answer to \cite[Question~5]{fmz}.
\begin{mainthm}\label{B}
Every class of $\UU$-mixing systems containing all lightly mixing systems contains all mildly mixing systems.
In particular there is no $\UU\subseteq\ZZ^*$ for which $\UU$-mixing coincides with light mixing.
\end{mainthm}
Consequently, the duality between $\mathcal{U}$-generated and $\mathcal{U}$-mixing factors of \cite{fmz} cannot be used to study light mixing.

The mechanism is a Gaussian construction.
The Gaussian system associated with the real centered Koopman representation of a mildly mixing system is lightly mixing and has exactly the same individual mixing ultrafilters.
Thus the classical Chacon transformation and its Gaussian counterpart agree on every one of these tests.
They are disjoint by Theorem~\ref{A}, even though one contains the other's centered Koopman representation.
In particular one cannot replace Furstenberg disjointness by spectral disjointness in this duality.

\subsection{Finite extensions and examples}
Let $\CC$ be the class of systems for which some escaping weak limit is a finite convex combination of Koopman operators of probability-preserving automorphisms.
We impose no commutation assumption on the automorphisms.
\begin{mainthm}\label{C}
If a transformation in $\CC$ admits such a combination with $r$ terms, it is partially rigid and is an extension of degree at most $r$ of its support factor.
The bound is sharp for every $r$.
Moreover, every member of $\CC$ has a support-generated two-point extension.
\end{mainthm}
The distinction between the two directions matters.
For arbitrary countably infinite abelian groups the degree bound and the inclusion $\CC\subseteq\HC$ persist.
The two-point assertion holds when the stabilizer takes only countably many values almost surely, in particular for all ergodic actions and for all actions of finitely generated abelian groups.
Without this hypothesis a two-term limit can occur in a system with no finite support-generated extension whatsoever.

Our examples also distinguish several of the classes just introduced.
The Helson--Parry construction gives continuum many pairwise disjoint mildly mixing members of $\HC\setminus\HH$ with a Lebesgue spectral component.
In particular, $\HH$ itself is not closed under factors.
Using the weak limits underlying Berk's theorem on three-interval exchanges \cite{berk}, we obtain the multiplier conclusion for all such exchanges.
We then construct a mildly mixing five-interval exchange in $\HH$ disjoint from every three-interval exchange.
Finally, if $\PP$ denotes the class of partially rigid systems, we exhibit a nontrivial $Z\in\HH$ for which
\[
                     \PP\subseteq M(\{Z\}^\perp).
\]
Thus $Z$ is disjoint from the entire characteristic class generated by $\PP$, which contains the characteristic class generated by $\CC$.

\paragraph*{Use of artificial intelligence.}
The author used OpenAI's ChatGPT and Codex extensively in this project, including to propose constructions, develop and check proofs, search for prior work and draft the manuscript.

\section{Preliminaries}\label{sec:setup}

We prove Theorem~\ref{A} for actions of countably infinite abelian groups.
The key step is Theorem~\ref{th:main}, which describes how adjoining the support factor affects independence.

\subsection{Systems, factors and joinings}

Unless specified otherwise, $G$ is a countably infinite discrete abelian group written additively.
A system $X=(X,\BB_X,\mu,T)$ consists of an action $T=(T^g)_{g\in G}$ by invertible probability-preserving maps on a standard probability space.
We identify factors with completed invariant sub-$\sigma$-algebras, and sets and functions that agree almost everywhere.
We write $U_X^g f=f\circ T^g$ and use real $L^2$ spaces except where complex scalars are needed.
This is the forward convention for Koopman operators.
Passing to the inverse convention replaces $p$ by $-p$ throughout, leaving the unrestricted definitions unchanged.

A joining of countably many systems is a probability on their product, invariant under the diagonal action, with the given coordinate marginals.
A joining of factors lifts to a joining of the original systems by sampling the extensions conditionally independently over the prescribed joining.
The lift is invariant by equivariance of the conditional probabilities.
In particular disjointness passes to factors, and the factors of countable joinings from a class $\mathcal A$ form its characteristic closure $\Ch(\mathcal A)$.
For a single target $Z$, the class $M(\{Z\}^\perp)$ is characteristic.
Indeed the lifting argument gives factor closure.
For a joining of countably many multipliers with a partner disjoint from $Z$, successively adjoining finitely many coordinates preserves disjointness from $Z$.
Testing on cylinder sets gives the countable assertion.
These are standard joining arguments \cite{glasner,kklr}.

\subsection{Limiting operators and mixing}
The notation $g\to\infty$ means leaving every finite subset of $G$.
Write $G^*=\beta G\setminus G$ for the free ultrafilters on $G$ \cite{hs}.
For $p\in G^*$ let
\[
     P_X^p=p\text{-}\lim_g U_X^g\quad(\wot),\qquad
     \mathcal W_\infty(X)=\{P_X^p:p\in G^*\}.
\]
The operator ball is weak-operator compact and metrizable on a separable Hilbert space.
Consequently $\mathcal W_\infty(X)$ is precisely the set of subsequential weak limits along escaping sequences.
Indeed every member of $p$ is infinite, so one can approximate a $p$-limit in successive neighborhoods while avoiding any prescribed initial finite sets.
Conversely one extends the tail filter of a convergent escaping sequence to a free ultrafilter.
The advantage of $p$ is that it specifies limits simultaneously on all systems.

A Markov operator is a positive operator preserving constants and integrals.
Such operators are contractions on $L^2$ by Jensen's inequality.
The operators $P_X^p$ are Markov and commute with the action by abelianness.
They and their adjoints restrict to the corresponding operators on every factor, since the factor subspace reduces every translate.
On independent products we have
\begin{equation}\label{tensor}
                  P_{X\times Y}^p=P_X^p\otimes P_Y^p
\end{equation}
by testing on elementary tensors.
A Markov operator $P$ on $X$ corresponds to the coupling $r_P$ and transition kernel $K_P$ given by
\[
  dr_P(x,y)=d\mu(x)K_P(x,dy),\qquad
  \int a(x)b(y)\,dr_P(x,y)=\int a\,Pb\,d\mu .
\]
In particular $r_{U_X^g}=(\Id,T^g)_*\mu$.
Weak operator convergence is equivalent to convergence of these couplings on all measurable rectangles, by approximation by simple functions.
Commutation with the action means precisely that the coupling is a self-joining.
The product coupling corresponds to the projection $\Theta_X$ onto the constants.

\begin{definition}
A system is \emph{lightly mixing} if
\[
 \liminf_{g\to\infty}\mu(T^g A\cap B)>0
       \quad\text{for all }A,B\text{ of positive measure}.
\]
It is \emph{strongly mixing} if the correlations on the left converge to $\mu(A)\mu(B)$ for all $A,B$.
It is \emph{mildly mixing} if no nonzero centered $f\in L^2(X)$ satisfies $U_X^{g_j}f\to f$ in norm along any escaping sequence.
\end{definition}
The last condition is equivalent to having no nontrivial rigid factor.
In fact the vectors rigid along a given sequence form a closed subspace, stable under the action by commutativity and under bounded Lipschitz functions by norm convergence.
Approximating indicators and multiplying bounded rigid vectors proves the assertion for the factor they generate.
For group actions see also \cite{sw,fmz}.
Light mixing implies mild mixing, since a nontrivial rigid factor has two disjoint positive-measure sets whose correlations tend to zero along the rigidity sequence.
For integer actions one may use positive times in each definition by interchanging the two sets or taking adjoints.

\subsection{The support factor}
Call a Markov operator $P$ \emph{positivity improving} if $P\ind_A>0$ almost everywhere for every $A$ of positive measure.
By the coupling formula, this means that $r_P$ gives positive mass to every rectangle whose sides have positive measure.
Light mixing is equivalent to this property for every $P_X^p$.
Indeed a failure of the lower bound gives an escaping sequence with correlation tending to zero.
In the other direction each lower bound is inherited by all the limits.

\begin{definition}
The \emph{support factor} of $X$ is the system on
\[
 \HF_X=\bigvee_{p\in G^*}\HF_X(p),\qquad
 \HF_X(p)=\sigma\bigl(\{P_X^p\ind_A=0\}: A\in\BB_X\bigr).
\]
We also write $\HF_X$ for this system.
A system is \emph{support-generated} if $\HF_X=\BB_X$.
\end{definition}
Taking complements gives the support formulation in the introduction.
Each $\HF_X(p)$ is invariant since $P_X^p$ commutes with the action.
Even for a nonabelian group, the full algebra $\HF_X$ is invariant, since conjugation by a Koopman operator permutes the escaping limits.
The word support always means measurable essential support.

\begin{proposition}\label{intrinsic}
The factor $\HF_X$ is trivial exactly when $X$ is lightly mixing.
Moreover $\HF_{\HF_X}=\HF_X$, and $\HF_X$ contains every support-generated factor of $X$.
The class $\HH$ is closed under countable joinings and $\HC=\Ch(\HH)$.
\end{proposition}
\begin{proof}
If positivity improvement fails, a zero set for some positive-measure $A$ has positive measure and has measure less than one because $\int P_X^p\ind_A=\mu(A)$.
The converse is immediate.

For idempotence put $P=P_X^p$, $B=\{P\ind_A=0\}$ and $C=\{P^*\ind_B=0\}$.
The set $C$ belongs to $\HF_X(p)$ by reduction to this factor.
Adjointness and nonnegativity give $A\subseteq C$ and
$\langle P\ind_C,\ind_B\rangle=0$.
Monotonicity now gives
\[
                   B=\{P\ind_C=0\}.
\]
Thus every generator is reproduced using a set in the factor itself.
Conversely the generators of a factor pull back to generators upstairs, since limiting operators restrict to factors.
This proves both idempotence and maximality.

In a joining of members of $\HH$ these pullbacks generate every coordinate, so the joining belongs to $\HH$.
The assertion about $\HC$ follows by the lifting argument above.
\end{proof}

\begin{remark}\label{compare}
As for transformations, write $\mathcal G_{G^*}$ for the class of $G^*$-generated systems.
The factor generated by the ranges of the operators $P_X^p$, $p\in G^*$, contains $\HF_X$.
Since a rigid system has the identity as an escaping limit, we obtain
\[
   \{\text{rigid systems}\}\subseteq\HH\subseteq\mathcal G_{G^*}.
\]
By \cite[Corollary~7(i)]{fmz}, every factor of a $G^*$-generated system is a multiplier of $\SM^\perp$.
In particular this holds for every member of $\HC$.
The joining and factor-closure arguments in Proposition~\ref{intrinsic} parallel \cite[Lemma~9 and Remark~16]{fmz}.

Both inclusions are strict for integer actions, as we show in Subsection~\ref{sec:chacon}.
The classical Chacon transformation is support-generated and mildly mixing.
For the associated Gaussian system of Section~\ref{sec:gauss}, the $\ZZ^*$-generated factor is full while the support factor is trivial.
\end{remark}

\subsection{The relative independence theorem}\label{sec:relative}

\begin{theorem}\label{th:main}
Let $Y,Z$ be independent factors of $\Omega$ and suppose $Z$ is lightly mixing.
Then $Y\vee\HF_\Omega$ is independent of $Z$.
More precisely, if just one $P_Z^p$ is positivity improving, then $Y\vee\HF_\Omega(p)$ is independent of $Z$.
\end{theorem}

We first approximate the product measure on $Z^2$ by couplings absolutely continuous with respect to $r_{P_Z^p}$.
Convergence on rectangles is essential here because absolute continuity with respect to the original coupling need not hold for the product measure.
Lifting these changes of measure to $\Omega^2$ will give an operator to which we can apply a conditional sampling argument as in \cite[Theorem~10]{fmz}.

\subsubsection{Reweighting a coupling}
\begin{lemma}\label{lem:packing}
Let $r$ be a coupling of $\nu$ with itself on $Z^2$ such that
\begin{equation}\label{eq:positive}
 r(C\times D)>0 \quad\text{whenever }\nu(C)\nu(D)>0.
\end{equation}
There are nonnegative $h_j\in L^1(r)$ such that $\theta_j=h_jr$ has both marginals exactly $\nu$ and $\theta_j$ converges on rectangles to $\nu\otimes\nu$.
\end{lemma}

\begin{proof}
First let $u_0,v_0$ be bounded nonnegative functions of equal integral.
We construct a measure absolutely continuous with respect to $r$ having marginals $u_0\nu,v_0\nu$.
Given $u_k,v_k$, let
\[
 d_k(z,z')=\min\{u_k(z),v_k(z')\}.
\]
Let $a_k,b_k$ be the densities of the two marginals of $d_k r$ with respect to $\nu$.
Since $r$ has both marginals $\nu$, we have $a_k\le u_k$ and $b_k\le v_k$.
Set $u_{k+1}=u_k-a_k$ and $v_{k+1}=v_k-b_k$.
The two sequences decrease to nonnegative limits $u_\infty,v_\infty$ of equal integral.
Moreover,
\[
 \sum_{k\ge0}\int d_k\,dr\le\int u_0\,d\nu<\infty.
\]
Hence $\min\{u_\infty(z),v_\infty(z')\}=0$ for $r$-almost every pair.
If the residual integral were positive, the two positivity sets would contradict \eqref{eq:positive}.
Both residuals therefore vanish and $(\sum_k d_k)r$ has the desired marginals.

For a finite partition $\alpha$, apply this construction to each $C,D\in\alpha$ with
\[
 u_0=\nu(D)\ind_C,\qquad v_0=\nu(C)\ind_D.
\]
The resulting measure is concentrated on $C\times D$ and has mass $\nu(C)\nu(D)$.
Summing over the cells gives a coupling with both marginals $\nu$ that agrees with the product on the partition rectangles.
Increasing finite generating partitions give the asserted sequence, since both marginals are fixed.
\end{proof}

\subsubsection{An operator on the ambient system}
Fix $p\in G^*$ and omit the superscript $p$ on limiting operators for the next two lemmas.
Let $(\Omega,m,L)$ be a system with factor map $\pi:\Omega\to Z$ and suppose $P_Z$ is positivity improving.
For an auxiliary system $(W,\omega,S)$, consider any invariant joining $\lambda$ of $\Omega$ and $W$ for which $(w,\pi x)$ has law $\omega\otimes\nu$.
Let
\[
 J_\lambda f(w,z)=\EE_\lambda[f(x)\mid w,\pi x=z].
\]
If $W$ is a factor of $\Omega$, we may use the graph joining.
Denote by $\Theta_Z$ the projection onto constants.

\begin{lemma}\label{lem:replacement}
There is a Markov operator $Q$ on $\Omega$, commuting with the $G$-action, with both of the following properties.
For all measurable $A,B\subseteq\Omega$,
\begin{equation}\label{eq:zeros}
 \langle P_\Omega\ind_A,\ind_B\rangle=0
 \quad\Longrightarrow\quad
 \langle Q\ind_A,\ind_B\rangle=0.
\end{equation}
For every $W$ and every joining $\lambda$ as above, the same $Q$ satisfies
\begin{equation}\label{eq:inter}
 J_\lambda Q=(P_W\otimes\Theta_Z)J_\lambda .
\end{equation}
\end{lemma}

\begin{proof}
Write $r_\Omega=r_{P_\Omega}$ and $r_Z=r_{P_Z}$.
The operators $P_\Omega,P_\Omega^*$ restrict to $P_Z,P_Z^*$ on the factor, since the factor subspace reduces every Koopman power.
In particular $(\pi\times\pi)_*r_\Omega=r_Z$.
Apply Lemma~\ref{lem:packing} to $r_Z$, and let $R_j$ be the Markov operator of $\theta_j=h_jr_Z$.
Then $R_j\to\Theta_Z$ weakly.

On $\Omega^2$ form the measures
\begin{equation}\label{eq:lift}
 d\gamma_j(x,x')=h_j(\pi x,\pi x')\,dr_\Omega(x,x').
\end{equation}
Each has both marginals $m$.
Indeed, under $r_\Omega$ the conditional law of $\pi x'$ given $x$ is the transition kernel of $P_Z$ at $\pi x$.
The integral of $h_j(\pi x,\pi x')$ against this kernel is one by the first marginal of $\theta_j$.
The adjoint gives the second marginal in exactly the same way.
Write $Q_j$ for the Markov operator of $\gamma_j$.
Each $Q_j$ satisfies \eqref{eq:zeros} by absolute continuity.

We claim that at every finite stage
\begin{equation}\label{eq:interj}
 J_\lambda Q_j=(P_W\otimes R_j)J_\lambda.
\end{equation}
To see this, $J=J_\lambda$ intertwines the Koopman translates and satisfies the module identity
\[
 JP_\Omega=(P_W\otimes P_Z)J,\qquad
 JM_{a\circ\pi}=(I\otimes M_a)J ,
\]
where $M_a$ denotes multiplication by a bounded function $a$.
The first identity follows by taking $p$-limits and testing the product powers against elementary tensors.
For a weight $h(z,z')=a(z)b(z')$, the two weighted operators are
\[
 M_{a\circ\pi}P_\Omega M_{b\circ\pi}
 \quad\text{and}\quad M_aP_ZM_b.
\]
The two identities give \eqref{eq:interj} with these operators.
The calculation extends by linearity to finite sums of rectangle weights.
For general $h_j$, approximate it in $L^1(r_Z)$ by such sums and test against bounded $f$ on $\Omega$ and bounded $g$ on $W\times Z$.
On each side the error is bounded by
\[
 \|f\|_\infty\|g\|_\infty\,\|h_j-h\|_{L^1(r_Z)} .
\]
On the left this uses the projection of $r_\Omega$ and the $L^\infty$ contraction $J^*$.
On the right it uses the product of the coupling of $P_W$ with $r_Z$ and the $L^\infty$ contraction $J$.
This proves \eqref{eq:interj} without a uniform bound on the densities.

Take a weak operator cluster point $Q_0$ of $Q_j$.
Positivity and the marginal identities pass to the limit, as does \eqref{eq:zeros}.
Since $R_j\to\Theta_Z$ weakly and all operators are contractions, \eqref{eq:interj} gives \eqref{eq:inter} for $Q_0$.
This choice of $Q_0$ works for all the joinings simultaneously, since the sequence $Q_j$ was constructed on $\Omega$ alone.

Finally, choose a F\o lner sequence $(F_N)$ in $G$ and take a weak operator cluster point $Q$ of
\[
 \frac1{|F_N|}\sum_{g\in F_N} U_\Omega^{-g}Q_0 U_\Omega^g .
\]
Every summand satisfies \eqref{eq:zeros} because $P_\Omega$ commutes with the action.
It satisfies \eqref{eq:inter} because $J$ intertwines the actions and $P_W\otimes\Theta_Z$ commutes with the product action.
The limit retains both identities and is Markov.
Conjugating the averages by $U_\Omega^h$ changes them in operator norm by at most $|(F_N+h)\triangle F_N|/|F_N|\to0$ for each $h\in G$, so $Q$ commutes with the action.
\end{proof}

\subsubsection{Recovering the zero sets}
We continue to fix one $p$.
Let
\[
 \DD=\sigma(Qf:f\in L^\infty(\Omega,m)).
\]
This is a factor since $Q$ commutes with the action.

\begin{lemma}\label{lem:indep}
In every joining $\lambda$ from Lemma~\ref{lem:replacement}, $W\vee\DD$ is independent of $Z$.
Moreover, for every bounded $f$ on $\Omega$ and every measurable $A\subseteq\Omega$,
\begin{align}
 Qf&=\EE_m[P_\Omega f\mid\DD],\label{eq:projection}\\
 \{Q\ind_A=0\}&=\{P_\Omega\ind_A=0\}\pmod m.\label{eq:eqsupp}
\end{align}
\end{lemma}

\begin{proof}
Let $K(x,du)$ be the probability kernel of $Q$.
Given $(x,w)$ with law $\lambda$, adjoin $u_1,\ldots,u_k$ independently with common law $K(x,\cdot)$.
The enlarged measure is invariant because commutation makes the kernel equivariant.
More explicitly, $K(L^g x,\cdot)=(L^g)_*K(x,\cdot)$ almost everywhere for each $g$, and the two marginal identities make every $u_i$ a copy of $\Omega$.

We show by induction that $(w,u_1,\ldots,u_k)$ is independent of $z=\pi x$.
This holds for $k=0$ by hypothesis.
If it holds at $k$, write $V=(w,u_1,\ldots,u_k)$ with its induced invariant measure.
The joint distribution of $x,V$ is an admissible joining for \eqref{eq:inter}.
Thus for bounded $f$,
\[
 \EE[f(u_{k+1})\mid V,z]
 =\EE[Qf(x)\mid V,z]
 =(P_V\otimes\Theta_Z)\EE[f(x)\mid V,z].
\]
The last expression depends only on $V$.
Together with independence of $V$ and $z$, this proves the induction step.

For bounded $a,b,f_1,\ldots,f_k$, conditional independence over $x$ now gives
\begin{align*}
 \EE_\lambda\!\left[a(w)b(z)\prod_{i=1}^k Qf_i(x)\right]
 &=\EE\!\left[a(w)b(z)\prod_{i=1}^k f_i(u_i)\right]\\
 &=\EE_\lambda\!\left[a(w)\prod_{i=1}^k Qf_i(x)\right]\int b\,d\nu .
\end{align*}
The finite linear combinations of $a(w)\prod_i Qf_i(x)$ form a unital algebra generating $W\vee\DD$.
The functional monotone class theorem proves the stated independence.

Taking $W$ trivial first shows that $\DD$ is independent of $Z$ in $\Omega$.
We can therefore use \eqref{eq:inter} again with $W=\DD$ and its graph joining.
Since $Qf$ is $\DD$-measurable, we obtain
\[
 Qf
 =\EE_m[Qf\mid\DD\vee Z]
 =P_\DD\EE_m[f\mid\DD]
 =\EE_m[P_\Omega f\mid\DD].
\]
Here $P_\DD$ denotes the original $p$-limit on the factor $\DD$.
The last equality holds because conditional expectation intertwines the Koopman translates.
This proves \eqref{eq:projection}.

Set $B=\{P_\Omega\ind_A=0\}$.
By \eqref{eq:zeros}, $Q\ind_A$ vanishes on $B$.
In the reverse direction, $C=\{Q\ind_A=0\}$ belongs to $\DD$, so \eqref{eq:projection} gives
\[
 \int_C P_\Omega\ind_A\,dm=\int_C Q\ind_A\,dm=0 .
\]
Nonnegativity gives $C\subseteq B$ modulo null sets, proving \eqref{eq:eqsupp}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Use the graph joining with $W=Y$ in Lemma~\ref{lem:indep}.
By \eqref{eq:eqsupp}, $\HF_\Omega(p)\subseteq\DD$, which proves the single-limit assertion.
If $Z$ is lightly mixing we can replace $Y$ by $Y\vee\HF_\Omega(p)$ and repeat this with any other $p$.
Every finite join obtained this way is independent of $Z$.
The union of these finite joins is an algebra generating $Y\vee\HF_\Omega$, so independence passes to the full join.
\end{proof}

\subsection{Disjointness and multipliers}

\begin{proof}[Proof of Theorem~\ref{A}]
Let $X\in\HH$, $Z\in\LM$ and $Y\perp Z$.
Given a joining $\eta$ of $X,Y$, consider any joining $\lambda$ of $(X\times Y,\eta)$ and $Z$.
In the ambient system $\Omega$ with measure $\lambda$ the $Y,Z$ coordinates are independent.
The $X$ coordinate is contained in $\HF_\Omega$ by pullback.
Theorem~\ref{th:main} yields $\lambda=\eta\otimes\nu$, where $\nu$ is the law of $Z$.
Thus $X\in\mk$, and the same holds for every factor of $X$ since $\mk$ is characteristic.
This proves the first multiplier inclusion.
For the second, suppose $X\in\mk$ for every $Z\in\LM$.
If $Y\in\LM^\perp$, every joining of $X$ and $Y$ is disjoint from each $Z\in\LM$, so $X\in M(\LM^\perp)$.

Taking $Y$ to be the one-point system gives $\LM\subseteq\HC^\perp$.
Every system outside $\LM$ has a nontrivial factor in $\HH$ by Proposition~\ref{intrinsic}, so cannot belong to $\HH^\perp$.
The remaining statements also follow from that proposition.
\end{proof}

\begin{corollary}
We have $\LM=\LM^{\perp\perp}$.
The class $\HC$ has a largest factor in each system, obtained by joining all its factors in $\HC$.
This factor is trivial exactly when the system is lightly mixing.
\end{corollary}
\begin{proof}
The first equality holds for any class of the form $\mathcal A^\perp$.
Separability of the measure algebra reduces the indicated join to a countable join.
The last claim follows from Theorem~\ref{A} and the inclusion of the support factor in this largest factor.
\end{proof}

\section{Light mixing is not determined by mixing ultrafilters}\label{sec:gauss}

We prove Theorem~\ref{B} for every countably infinite abelian $G$.
For $\UU\subseteq G^*$, recall that $X$ is $\UU$-mixing if $P_X^p=\Theta_X$ for all $p\in\UU$ \cite{fmz}.
We construct two systems with the same set of mixing ultrafilters, exactly one of which is lightly mixing.

\subsection{Gaussian operators}
We recall a concrete form of second quantization \cite{janson}.
Let $H$ be a real separable Hilbert space and $X_h$, $h\in H$, its isonormal Gaussian process.
Thus $h\mapsto X_h$ is linear in $L^2$, the variables are jointly centered Gaussian, and $\EE X_hX_k=\langle h,k\rangle$.
Use the product standard Gaussian space $(\Omega_H,\gamma)$ of the coordinates in an orthonormal basis, with no additional variables.
The exponential vectors
\[
               e(h)=\exp(X_h-\|h\|^2/2)
\]
satisfy $\langle e(h),e(k)\rangle=\exp\langle h,k\rangle$ and span a dense subspace.
Indeed orthogonality to these vectors forces every finite-dimensional conditional expectation to vanish by uniqueness of the Laplace transform.
In particular they depend continuously on $h$ in $L^2$.

For a contraction $P$ on $H$ let $D=(I-P^*P)^{1/2}$, take an independent copy $W$ of $X$, and put
\[
             Y_h=X_{Ph}+W_{Dh},\qquad
             \Gamma(P)F(X)=\EE[F(Y)\mid X].
\]
The covariance identity shows that $Y$ has law $\gamma$.
Direct Gaussian integration gives
\begin{equation}\label{gaussid}
 \Gamma(P)e(h)=e(Ph),\qquad
 \langle\Gamma(P)e(h),e(k)\rangle=\exp\langle Ph,k\rangle .
\end{equation}
Thus $\Gamma$ is multiplicative, weak-operator continuous on contractions, and $\Gamma(0)=\Theta$.
On the first chaos $\{X_h:h\in H\}$ it acts by $P$.
An orthogonal representation $V$ of $G$ gives a Gaussian system $\mathcal G(V)$ with Koopman representation $\Gamma(V^g)$.
Indeed each orthogonal map gives the measure-preserving change of coordinates $X_h\mapsto X_{V^gh}$, and countability allows all the action identities to hold on a common conull set.

\begin{lemma}\label{gpos}
If $\|Ph\|<\|h\|$ for each nonzero $h\in H$, then $\Gamma(P)$ is positivity improving.
\end{lemma}
\begin{proof}
We need no uniform bound below one on the operator norm.
Put $E=(I-PP^*)^{1/2}$.
The operator $E$ has dense range, since a nonzero vector $u$ with $PP^*u=u$ would give equality of norms at $P^*u\ne0$.
Polynomial approximation to the square root gives $P^*E=DP^*$.

Let $B$ have positive Gaussian measure, and put $A=\{X:\Gamma(P)\ind_B(X)=0\}$.
Translation of the input Gaussian coordinates by $Ea$ adds $\langle Ph,Ea\rangle=\langle Dh,P^*a\rangle$ to $Y_h$.
This is exactly the change produced by translating the independent coordinates $W$ by $P^*a$.
For fixed $a$ it suffices to make this comparison on the countably many coordinate functions.
By the Gaussian translation formula \cite{cm,janson} the shifted noise has equivalent law.
Therefore $A$ is invariant modulo null sets under translation by $Ea$ for every $a$.
The same formula gives
\[
              \langle\ind_A,e(Ea)\rangle=\gamma(A).
\]
By density of the range of $E$, continuity and totality of the exponential vectors, $\ind_A$ is a constant.
It cannot be one since $\int\Gamma(P)\ind_B\,d\gamma=\gamma(B)>0$.
\end{proof}

\subsection{Gaussian systems associated with a mildly mixing action}
\begin{lemma}\label{strict}
If $X$ is mildly mixing, then for each $p\in G^*$ and nonzero $f\in L^2_0(X)$ we have $\|P_X^pf\|_2<\|f\|_2$.
\end{lemma}
\begin{proof}
Choose $g_n\to\infty$ with $U_X^{g_n}\to P_X^p$ weakly.
Equality would give norm convergence on $f$, since the vectors have constant norm.
Choose pairs of indices $i_k,j_k\to\infty$ with $g_{j_k}-g_{i_k}$ escaping, possible by avoiding successively larger finite sets.
The Cauchy condition gives rigidity of $f$ along these differences.
\end{proof}

\begin{theorem}\label{replacementGaussian}
For any system $X$ let $V$ be its Koopman representation on $L^2_0(X;\RR)$, and let $Y=\mathcal G(V)$.
Then for every $p\in G^*$,
\[
          P_Y^p=\Theta_Y\quad\Longleftrightarrow\quad P_X^p=\Theta_X.
\]
Moreover $Y$ is lightly mixing if and only if $X$ is mildly mixing.
\end{theorem}
\begin{proof}
By \eqref{gaussid} we have $P_Y^p=\Gamma(P_X^p|_{L^2_0})$.
This is the projection onto constants exactly when the restriction is zero, by testing on the first chaos.
For mildly mixing $X$, Lemmas~\ref{strict} and~\ref{gpos} give positivity improvement for all $P_Y^p$.
Conversely a rigid vector of $X$ in the centered space gives a rigid first-chaos vector of $Y$, impossible under light mixing.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B}]
If every lightly mixing system is $\UU$-mixing, apply this to $Y$ in Theorem~\ref{replacementGaussian} for arbitrary mildly mixing $X$.
Then $X$ is $\UU$-mixing.
For $\ZZ$, the classical Chacon example of Subsection~\ref{sec:chacon} is mildly mixing but fails light mixing.
For general $G$, Proposition~\ref{prop:mild-abelian} in Appendix~\ref{sec:mild-abelian} supplies such an action.
Thus even the set of all individual mixing ultrafilters cannot decide light mixing.
This also handles $\UU=\varnothing$.
\end{proof}

\section{The class \texorpdfstring{$\CC$}{C} and finite extensions}\label{sec:classC}

A system belongs to $\CC$ if for some $P\in\mathcal W_\infty(X)$,
\begin{equation}\label{combo}
        P=\sum_{i=1}^r a_i U_{S_i},\qquad
        a_i>0,\qquad \sum_{i=1}^r a_i=1,
\end{equation}
where the $S_i$ are invertible probability-preserving transformations on $X$.
Here $U_{S_i}f=f\circ S_i$.
We neither assume that the $S_i$ belong to the action nor that they commute with it.

In proving Theorem~\ref{C} we consider extensions in both directions.
We first bound the degree of $X$ over $\HF_X$.
We then construct a support-generated extension of $X$, with two points in each fiber when the stabilizer takes only countably many values almost surely.

\subsection{Partial rigidity and the degree bound}\label{sec:degree}

A system is \emph{partially rigid} if for some $a>0$ and some $g_j\to\infty$,
\[
       \liminf_j\mu(A\cap T^{-g_j}A)\ge a\mu(A)\qquad(A\in\BB_X).
\]
Equivalently $r_Q\ge a\Delta_\mu$ for some escaping limit $Q$, where $\Delta_\mu$ is the diagonal measure.
Indeed pass to a limit along the sequence and apply the lower bound to $A\cap B$ to obtain the measure inequality on $A\times B$.
Disjoint unions and a monotone class argument give the inequality on all measurable sets.
Compare \cite{fr,fl05,fmz}.
In particular \cite[Theorem~7]{fmz} gives a finite extension over a factor generated by the full range of a limiting operator under partial rigidity.
The finite sum in \eqref{combo} permits a degree estimate over the smaller support factor.

\begin{proposition}\label{degree}
A system satisfying \eqref{combo} is partially rigid with constant at least $\sum_i a_i^2\ge 1/r$.
Its conditional measures over $\HF_X$ are uniform probabilities on sets of at most $r$ points.
If $X$ is ergodic their cardinality is constant almost everywhere.
These assertions hold even for nonabelian countably infinite groups.
\end{proposition}
\begin{proof}
If $U_X^{g_j}\to P$ weakly, then $Q=P^*P$ is also an escaping limit.
Take iterated limits of $(U_X^{g_i})^*U_X^{g_j}$ first in $j$ and then in $i$, diagonalizing while avoiding successively larger finite sets of group elements.
The diagonal terms of $P^*P$ contribute $(\sum_i a_i^2)\Delta_\mu$ to the coupling.
The remaining terms are nonnegative measures.

Let $\pi$ represent $\HF_X$ and write
\[
                        F(x)=\{S_1x,\ldots,S_rx\}.
\]
On a standard Borel model tests of the form $\{P\ind_A>0\}$ for $A$ in a countable topological base determine $F(x)$.
Indeed they record exactly which basic open sets meet this finite set.
Taking Borel versions and deleting a null set, $F$ is constant on each remaining fiber of $\pi$.
If $x,y$ lie in the same fiber, then $S_1y\in F(x)$, which allows at most $r$ values of $y$ by injectivity.
Hence the conditional measures have at most $r$ atoms and no diffuse part.

For uniformity, each map $S_1^{-1}S_i$ restricted to $\{x:\pi(S_1^{-1}S_i x)=\pi(x)\}$ is a measure-preserving partial bijection within fibers.
By uniqueness of disintegration it preserves conditional mass on its domain in almost every fiber.
These finitely many maps link each pair of atoms in a fiber, proving uniformity.
Invariance of the cardinality gives the ergodic assertion.
\end{proof}

\subsection{Sharpness for every degree}
We give integer examples, using an odometer version of the adjacent-digit construction underlying the Rudin--Shapiro and Mathew--Nadkarni examples \cite{mn,mst,tahay}.
The cylinder calculation will also show that the entire added part is mixing in the sense of matrix coefficients.

For a prime power $q$ let $R$ add one to the $q$-adic integers with Haar measure.
Label the digits $0,\ldots,q-1$ by the elements of $\mathbb F_q$ using any bijection, and use $x_j$ for the label in position $j$, starting with the least significant digit.
The odometer uses ordinary digits for addition.
In the field we define the cocycle by
\[
             \varphi(x)=\sum_{j\ge0}
               \bigl((Rx)_j(Rx)_{j+1}-x_j x_{j+1}\bigr).
\]
Only finitely many terms are nonzero almost surely.
Form $S(x,u)=(Rx,u+\varphi(x))$ on the product with the uniform additive group of $\mathbb F_q$.
For $n>0$ the cocycle sum is given by the same formula with $R^n$ in place of $R$.

For a nontrivial additive character $\chi$ test the subspace $f(x)\chi(u)$ on two functions depending on the first $m$ digits of $x$ and this character.
All correlations are zero for $n\ge q^m$.
In fact, let $k$ be the last digit changed in adding $n$.
Then $k\ge m$ and the event that the last changed digit is $k$ is determined by the digits through $k$, since it requires that the addition terminate with no outgoing carry.
Conditional on these digits the phase contains the factor
\[
            \chi\bigl(((R^nx)_k-x_k)x_{k+1}\bigr)
\]
with nonzero coefficient, and all other factors including the tests are fixed.
Averaging the independent uniform digit $x_{k+1}$ gives zero.
Approximation and adjoints give mixing on the orthogonal complement of the base.

For $r\ge2$ write $r$ as a product of powers of distinct primes, and take the independent product of these constructions for those prime powers.
The base rotation is ergodic by the Chinese remainder theorem and rigid along $r^j$.
Each nontrivial fiber character has at least one mixing coordinate, so the full system is ergodic and all escaping limits annihilate the orthogonal complement of the base.
Along $r^j$ the limit is conditional expectation onto the base, the average of the $r$ fiber translations.
Its support factor is exactly the base, of degree $r$.
For $r=1$ take any rigid system.

\subsection{Support-generated extensions}\label{sec:covers}

We now construct an extension in which the supports distinguish the points in each fiber as well as the base points.
A two-point extension here has uniform conditional probabilities on two points.
In a finite extension we only require almost surely finite conditional supports.

\begin{theorem}\label{cover}
For every countably infinite abelian group, $\CC\subseteq\HC$.
If $X\in\CC$ and the stabilizer $G_x=\{g:T^gx=x\}$ takes only countably many values on a conull set, then $X$ has a support-generated two-point extension.
This applies in each of the following cases.
\begin{enumerate}
\item The action is essentially free or ergodic.
\item The group has only countably many subgroups, in particular if it is finitely generated.
\end{enumerate}
\end{theorem}

The idea is to retain the diagonal part of a weak limit on the odd functions of a binary extension and cancel all other terms there.
On even functions we keep the whole limit.
In the resulting transition kernel the point of departure can be recognized as the unique point over which just one sheet occurs.

\subsubsection{Separating the diagonal by signs}
We give the details of the approximation on a free action.
Only finite sets of translates are used.
The selection of representatives below uses the F\o lner property, in the spirit of the tower arguments for amenable actions \cite{orn}.

\begin{lemma}\label{signs}
Suppose the action is essentially free and $U_X^{t_j}\to Q$ weakly, with $t_j\to\infty$.
Assume also that
\begin{equation}\label{avoid}
       m t_j\ne g\quad\text{eventually for every fixed }m\in\ZZ,\quad
                   g\in G\setminus\{0\}.
\end{equation}
Write $\beta(x)=K_Q(x,\{x\})$.
There are a subsequence $t_{j_l}$ and measurable signs $\sigma_l:X\to\{-1,1\}$ with
\[
 \|\sigma_l\circ T^g-\sigma_l\|_2\to0\quad(g\in G),\qquad
 M_{\sigma_l} U_X^{t_{j_l}} M_{\sigma_l}\xrightarrow{\wot}M_\beta.
\]
\end{lemma}
\begin{proof}
Work on a free conull Borel model, which is nonatomic since $G$ is infinite.
Fix a finite set $E\subset G$, finitely many real product tests $f(x)h(y)$ with both factors bounded by one, and an error parameter $\epsilon>0$.
Let $q=r_Q$ and choose a finite measurable partition $\alpha$ such that
\[
        q\{(x,y):\alpha(x)=\alpha(y),\ x\ne y\}<\epsilon .
\]
Here $\alpha(x)$ denotes the atom containing $x$.
Increasing finite separating partitions have this property by continuity from above.

\paragraph{A nearly invariant choice of a point.}
There are a finite $F\subset G$ and a measurable map $b(x)=T^{s(x)}x$, $s(x)\in F$, such that
\begin{equation}\label{anchor}
                  \mu\{b(T^g x)\ne b(x)\}<\epsilon\qquad(g\in E).
\end{equation}
Indeed, take $F$ so that $\sum_{g\in E}|F\triangle(F+g)|/|F|<\epsilon/2$.
Choose $b(x)$ to be the site of least priority in $\{T^u x:u\in F\}$.
For a measurable implementation assign independent uniform priorities to cells of a fine finite separating partition, breaking ties by a fixed order on $F$.
As the partitions refine, the different sites in the two windows for $x,T^g x$ have different cells for almost every $x$, by freeness.
Their least priorities then agree whenever the minimum on the union occurs in the intersection.
The expected measure of disagreement tends to $|F\triangle(F+g)|/|F\cup(F+g)|$.
Integration and the sum over $E$ yield a deterministic choice satisfying \eqref{anchor}.

Take a finite partition $\mathcal D$ of $X$ refining all $T^s\alpha$, $s\in F$.
Partition $X$ into the finitely many types
\[
             \xi(x)=(s(x),\mathcal D(b(x))).
\]
Equality of types implies equality of $\alpha$-atoms.
Write $C_\xi=\{(x,y):\xi(x)=\xi(y)\}$.
The integrals of $fh\ind_{C_\xi}$ against $q$ differ from $\int f h\beta\,d\mu$ by at most $\epsilon$.
Here and below $fh$ on a pair denotes $f(x)h(y)$.

\paragraph{A sign at the chosen point.}
Choose a large integer $L$ with $4/L<\epsilon$.
By \eqref{avoid} take $a=t_j$ arbitrarily far out with
\[
       m a\notin (F-F)\setminus\{0\}\quad (|m|\le L+1)
\]
and with all the integrals of $fh\ind_{C_\xi}$ on the graph of $T^a$ within $\epsilon$ of their $q$-integrals.
The latter condition uses only finitely many rectangle tests, up to bounded simple approximation.

Use a fresh finite partition $\mathcal P$ from an increasing separating sequence.
To each pair of cells $(D,C)\in\mathcal D\times\mathcal P$ assign an independent uniform priority and an independent fair sign, all choices mutually independent.
For $x$, take the sign $\sigma(x)$ of the least-priority label among
\[
 \bigl\{(\mathcal D(b(x)),\,\mathcal P(T^{ia}b(x))):0\le i<L\bigr\}.
\]
The sign is a function of $b(x)$, so \eqref{anchor} bounds its squared translation errors by $4\epsilon$.

Put $y=T^a x$.
In the limit as $\mathcal P$ refines, the cells distinguish all distinct sites of the two finite windows, for almost every $x$.
If $\xi(x)=\xi(y)$, then $b(y)=T^a b(x)$ and the windows differ by a shift of one place.
Their minima agree with probability at least $1-2/L$.
Indeed if the order of $a$ is at most $L$ the windows coincide, and otherwise at most two sites lie in their symmetric difference.
If the types differ, the two label sets are disjoint in the limit.
This is immediate for different $\mathcal D$-cells.
For different $s(x),s(y)$ a common site would give
\[
               (i-i'-1)a=s(y)-s(x)\ne0,\qquad 0\le i,i'<L,
\]
contrary to the choice of $a$.
Thus the expected product of signs differs in the limit from $\ind_{C_\xi}(x,y)$ by at most $2/L$, by independence of signs from priorities.

For each test, the variance of
$\int f(x)h(T^a x)\sigma(x)\sigma(T^a x)\,d\mu(x)$ tends to zero as $\mathcal P$ refines.
Indeed for two independent starting points the two collections of sites lie in disjoint orbits almost surely, by countability and nonatomicity.
The finite label sets are eventually disjoint, so the corresponding products have covariance zero eventually.
Integrate this assertion by dominated convergence.
Consequently we can fix one realization making all finitely many integrals differ from $\int f h\beta\,d\mu$ by at most $4\epsilon$.
Exhaust $G$, use a countable dense collection of bounded tests up to scaling, and let $\epsilon$ tend to zero.
This proves the lemma.
\end{proof}

\subsubsection{The binary extension}
\begin{proof}[Proof of Theorem~\ref{cover}]
Suppose first that $X$ is essentially free.
Take $g_i\to\infty$ giving the weak limit $P$ of \eqref{combo}.
Thin the sequence so that for each $m\in\ZZ$ the sequence $mg_i$ is eventually constant or eventually injective, by successive thinning and diagonalization.
There is a sequence of differences $t_j=g_{v_j}-g_{u_j}$ with $U_X^{t_j}\to Q=P^*P$ weakly satisfying \eqref{avoid}.
At stage $j$ impose the first $j$ avoidances and weak tests.
Take $u_j$ large first, using $U_X^{-g_{u_j}}P\to P^*P$ and eventual constancy for the relevant $m$.
Next take $v_j$ large, using $U_X^{g_{v_j}}\to P$ and omitting finitely many indices from the injective sequences.
Include $t_j\ne0$ and avoidance of increasing finite sets to ensure escape.

The kernel $K_Q$ has finite support in each row almost surely, and $\beta(x)\ge\sum_i a_i^2>0$ by Proposition~\ref{degree}, where the $a_i$ in this sum are the weights of \eqref{combo}.
A sign cocycle $c$ satisfies
\[
 c(g+h,x)=c(g,T^h x)c(h,x),\qquad c(g,x)\in\{-1,1\}.
\]
It gives the action $(x,v)\mapsto(T^g x,c(g,x)v)$ with a uniform independent sign $v$.
On odd functions $vf(x)$ the action is represented by $V_c^g=M_{c(g,\cdot)}U_X^g$.

Consider the closure of the coboundaries $c_b(g,x)=b(T^g x)b(x)$ in the space of sign cocycles with convergence in measure for each $g$.
This is a complete metrizable space, since the cocycle equations are closed in the countable product of complete spaces of measurable signs.
Let $d$ metrize weak operator convergence on the contraction ball.
For each $k,N\ge1$ the set
\[
          \bigcup_{j\ge N}\{c:d(V_c^{t_j},M_\beta)<1/k\}
\]
is open in this closure, since for fixed $t_j$ convergence is even strong.
It is dense.
In fact, at every coboundary $c_b$, the signs from Lemma~\ref{signs} give $c_{b\sigma_l}\to c_b$ and
\[
 V_{c_{b\sigma_l}}^{t_{j_l}}
     =M_b M_{\sigma_l}U_X^{t_{j_l}}M_{\sigma_l}M_b
     \longrightarrow M_bM_\beta M_b=M_\beta
\]
weakly.
Baire's theorem gives a cocycle $c$ with the desired odd limit on a subsequence.
The even limit remains $Q$.

The limiting kernel at $(x,v)$ is now
\begin{equation}\label{sheet}
 \beta(x)\delta_{(x,v)}
 +\frac12\int_{y\ne x}(\delta_{(y,1)}+\delta_{(y,-1)})\,K_Q(x,dy).
\end{equation}
This follows by testing on even and odd functions.
Its finite support determines $(x,v)$ as the unique point whose opposite sign is absent over the same base point.
The countably many hitting tests of Proposition~\ref{degree} therefore separate points on a conull Borel set.
The Borel injection theorem gives the full $\sigma$-algebra.

In general the stabilizer map is invariant by commutativity.
If it has essentially countable range, partition into invariant sets of constant stabilizer $H$ and discard null pieces.
The restriction still has a finite-sum limit on each piece.
Indeed $P$ fixes the indicator of each invariant piece, so by positivity all the $S_i$ preserve each piece modulo null sets.
If $H$ is infinite the action and its trivial double are rigid along an escaping sequence in $H$.
If $H$ is finite, the $G/H$-action is free and the sequence giving $P$ still escapes in $G/H$.
Lift the resulting binary extension back to $G$.
Every escaping sequence in the quotient has escaping representatives.
The extensions on the pieces combine since invariant sets are support sets and any limit on a piece can be realized by restricting a limit upstairs, by subsequence compactness.
For ergodic actions the stabilizer is almost surely constant by invariance of each of the countably many membership tests.
Every subgroup of a finitely generated abelian group is finitely generated, proving the second special case.

Finally, take any $X\in\CC$.
Choose a free rotation action of $G$ on a compact metrizable abelian group $K$.
For instance take the closure of the image in a countable product of circles under a countable family of characters separating points, with Haar measure.
Along a subsequence giving $P$ the translating elements in $K$ converge to a single element $k$.
Continuity of translations in $L^2(K)$ gives the product limit $P\otimes U_{R_k}$.
Thus $X\times K\in\CC$ and this action is free.
Its support-generated double has $X$ as a factor.
\end{proof}

Together with Proposition~\ref{degree} and the sharpness examples, Theorem~\ref{cover} proves Theorem~\ref{C} since every subgroup of $\ZZ$ is cyclic.

\subsection{An action with no finite support-generated extension}

The proof of Theorem~\ref{cover} uses an auxiliary rotation to obtain a free action when the stabilizer need not have essentially countable range.
We give an example in which no finite extension suffices, even though \eqref{combo} has only two summands.

\begin{theorem}\label{nofinite}
For $G=\bigoplus_{j\ge0} C_{2^\infty}$ there exists an action $X\in\CC$ with a weak limit $(I+U_R)/2$, for an involution $R$, such that no finite extension of $X$ belongs to $\HH$.
\end{theorem}

\begin{proof}
Write $D=\ZZ[1/2]/\ZZ$ for the Pr\"ufer $2$-group, $D_m=\{u:2^m u=0\}$ and $h=1/2+\ZZ$.
Let $S$ be the Bernoulli shift of $D$ on $Y=\{0,1\}^D$ with the fair product measure $\nu$.
This shift is strongly mixing by cylinder independence.
Let $\Omega=\ZZ_2^{\NN}$ be the product of copies of the $2$-adic integers with product Haar probability $\rho$ and coordinate variables $\omega_j$, $j\ge1$.
A $2$-adic integer acts on $D_m$ by multiplication by its residue modulo $2^m$.
Set
\[
         \psi_\omega(g)=g_0+\sum_{j\ge1}\omega_jg_j,\qquad
         T^g(\omega,y)=(\omega,S^{\psi_\omega(g)}y).
\]
The sum is finite and $\psi_\omega:G\to D$ is a homomorphism split by the zeroth coordinate.
The sequence with $h$ in position $j$ and zero elsewhere gives the limit $(I+U_R)/2$ on $X=\Omega\times Y$, where $R(\omega,y)=(\omega,S^h y)$.
Indeed $\omega_jh$ is uniform on $\{0,h\}$ and independent of all fixed initial coordinates for large $j$.
Approximate tests by such cylinder functions, allowing arbitrary dependence on $y$.

Let $\widetilde X$ be any finite extension.
Disintegrate over the invariant parameter $\omega$.
For almost every $\omega$ the conditional system is a finite extension of $(Y,\nu)$ and the kernel of $\psi_\omega$ acts within the finite fibers over $y$.
All assertions about individual group elements and the action laws may be imposed simultaneously since $G$ is countable.
This kernel is a direct summand of a divisible abelian group and is divisible.
It has no nontrivial finite image, so its action on each finite conditional support is trivial almost everywhere.
Thus the conditional action has the form $V_\omega^{\psi_\omega(g)}$ for a $D$-action $V_\omega$ extending $S$, obtained by restriction to the zeroth summand.
Write $\widetilde R$ for the action of $h$ in this summand.
It is nontrivial because it projects to $R$.

We show that every escaping weak limit upstairs has range in the fixed space of $\widetilde R$.
Pass to a subsequence on which the orders of the escaping elements $g_n$ are bounded or tend to infinity.

\paragraph{Bounded orders.}
Suppose the orders are at most $2^m$.
Conditional on any fixed first $N$ coefficients, the law of $\psi_\omega(g_n)$ is invariant under translation by $h$ for all sufficiently large $n$.
Indeed there must be a nonzero coordinate beyond $N$, since $D_m^{N+1}$ is finite.
Its contribution is independent and uniform on a nontrivial subgroup of $D_m$, hence on a subgroup containing $h$.
For two bounded tests upstairs let $F_u(\omega)$ denote their conditional matrix coefficient at $V_\omega^u$.
The matrix coefficient at $g_n$ is
\[
             \sum_{u\in D_m}\int_{\{\psi_\omega(g_n)=u\}}
                                      F_u(\omega)\,d\rho(\omega).
\]
Approximate the finitely many $F_u$ in $L^1$ by functions of a common finite prefix.
The displayed sum changes by $o(1)$ if $F_u$ is replaced by $F_{u+h}$, as required.

\paragraph{Unbounded orders tending to infinity.}
We first record a fact about a finite extension $V$ of the Bernoulli action $S$ of $D$.
Every escaping graph limit for $V$ has range in its invariant subspace.
Indeed $V$ has no nontrivial eigencharacters.
If a nonzero eigenfunction has character $\chi$, normalize it to modulus one on its nonzero set and zero elsewhere.
For some $k\ge1$ the conditional expectation of its $k$-th power over $Y$ is nonzero.
Otherwise on almost every fiber the finite distribution would have all positive moments zero, impossible if it charges nonzero points, by the Vandermonde determinant on the distinct nonzero values.
This gives an eigenfunction of $S$ with character $\chi^k$.
Mixing forces $\chi^k=1$, and divisibility forces $\chi=1$.

An escaping graph limit on $V$ projects to $\nu\otimes\nu$ and is absolutely continuous with respect to the product of the extension measure with itself.
Indeed over almost every base pair its conditional law is carried on the two finite conditional supports, where the product conditional probability charges every point.
Its density is invariant under the diagonal action.
An invariant $L^2$ function on the product is invariant under each coordinate action separately in the absence of nontrivial eigencharacters.
To see this, the corresponding Hilbert--Schmidt operator intertwines the action with itself.
The nonzero eigenspaces of its absolute value and of the absolute value of its adjoint are finite-dimensional invariant spaces, hence consist of invariant vectors by simultaneous diagonalization.
Apply this to bounded truncations of the density.
The resulting separate invariance proves the fact, including when the extension is nonergodic.

Now $\psi_\omega(g_n)$ escapes in probability.
If the largest order of a coordinate with index at least one is $2^{k_n}$ (take $k_n=0$ for a zero tail), the law is uniform on $g_{n,0}+D_{k_n}$.
For fixed $m$ this coset misses $D_m$ if the order of $g_{n,0}$ exceeds both $2^{k_n}$ and $2^m$.
Otherwise, once the total order is greater than $2^m$, the probability of $D_m$ is at most $2^{m-k_n}$ with $2^{k_n}$ equal to the total order.
Pass to a further subsequence escaping almost surely by a diagonal choice and Borel--Cantelli.
For almost every $\omega$ the fact just proved implies
\[
        F_{\psi_\omega(g_n)+h}(\omega)-F_{\psi_\omega(g_n)}(\omega)
                   \longrightarrow0,
\]
since every subsequence admits a further weak operator limit on that conditional space.
Integrating by dominated convergence proves the desired invariance in this case as well.

All support sets upstairs are therefore $\widetilde R$-invariant.
They cannot generate the whole system, since $\widetilde R$ acts nontrivially on the Bernoulli coordinate.
\end{proof}

\section{Examples}\label{sec:examples}
\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}

Throughout this section the acting group is $\ZZ$.
For the Chacon transformations of Subsection~\ref{sec:chacon} and the interval exchanges of Subsection~\ref{sec:iet}, we obtain weak limits that are finite convex combinations of powers of the transformation itself.
For an aperiodic transformation, one such limit suffices for support generation.
\begin{lemma}\label{finite}
If $T$ is aperiodic and an escaping weak limit is $\sum_{k\in E}p_k U_T^k$ for a finite nonempty $E\subset\ZZ$ and positive $p_k$, then $T\in\HH$.
\end{lemma}
\begin{proof}
Write $a=\min E$, $b=\max E$.
The support $B$ for $A$ is $\bigcup_{k\in E} T^{-k} A$.
If $T^jA$ for $|j|\le b-a$ are pairwise disjoint, then $T^a B\cap T^b B=A$.
A countable measurable partition into pieces with this disjointness exists.
Indeed one can separate each finite orbit segment by disjoint sets from a countable separating algebra, pull them back to the starting point and disjointify the resulting countable cover.
Apply the identity to every subset of each piece.
\end{proof}

\subsection{Chacon transformations and their extensions}\label{sec:chacon}

\subsubsection{A continuum of pairwise disjoint transformations}
Start with the three-cut construction of Chacon \cite{chacon}.
Choose a binary sequence $e$.
At stage $n$, cut into three equal columns and insert a single spacer in the first internal gap if $e_n=0$ and the second if $e_n=1$.
Call the transformation $T_e$ and its tower heights $h_n$, so $h_{n+1}=3h_n+1$.
The choice $e_n=1$ for every $n$ gives the classical example.
Del Junco, Rahe and Swanson \cite{drs} proved minimal self-joinings for this family.
Fieldsteel's isomorphism criterion \cite{field} is eventual agreement of the codes.
In fact, codes differing infinitely often give disjoint transformations, as in Rudolph \cite{rud}.
For these attributions and a more general disjointness theorem see Gao and Hill \cite[Introduction and Corollary~3.4]{gh}.

For $T=T_e$ we have
\begin{equation}\label{chacon}
 U_T^{h_n+1}\ \xrightarrow{\wot}\ (I+U_T)/2 .
\end{equation}
Indeed the $3^k$ copies of tower $n$ in tower $n+k$ have $(3^k-1)/2$ gaps of each length zero and one, by induction.
On a copy followed by a gap of length one the shift by $h_n+1$ preserves the level index.
On a copy followed by a gap of length zero it advances it by one except at the top.
For two unions of levels of tower $n$ this gives the claimed correlation up to an error bounded by a constant times $3^{-k}+h_n^{-1}$ plus the measure outside tower $n$.
Let $k$ tend to infinity and use that the towers approximate all measurable sets as $n\to\infty$.
See also \cite[Theorem 2.2]{ch} for the classical Chacon map.
Lemma~\ref{finite} gives $T_e\in\HH$.

For completeness these maps are ergodic since every invariant set has constant relative density across the levels of each tower and the level partitions approximate all sets.
Equation~\eqref{chacon} excludes every eigenvalue $\lambda\ne1$, since $|(1+\lambda)/2|<1$.
Thus $T_e$ is weakly mixing.
Minimal self-joinings means here that every ergodic self-joining is the product or the graph of a power.
It follows that the centralizer consists only of powers, by considering graph joinings, and the system is prime.
Indeed the relatively independent self-joining over a nontrivial factor has no product component, and only the identity graph can occur since the factor is weakly mixing and aperiodic.
Rigidity would make the closure of the powers in the Polish group of measure-preserving automorphisms a nondiscrete countable Polish group, contradicting the Baire theorem.
Primeness now gives mild mixing.

In particular these nontrivial systems are not lightly mixing.
This can also be seen directly by taking a set $A$ of measure strictly between zero and $1/2$ and testing against the complement of $A\cup T^{-1}A$ in \eqref{chacon}.
For further background on rigidity sequences see \cite{bdjlr}.

For the Gaussian action associated with the centered Koopman representation of the classical Chacon map, the limit corresponding to \eqref{chacon} on the first chaos has dense range there.
Indeed $-1$ is not an eigenvalue, so $I+U_T$ has dense range.
The first chaos generates the Gaussian space, proving the claim in Remark~\ref{compare} about the $\ZZ^*$-generated factor.
The Gaussian system is lightly mixing by Theorem~\ref{replacementGaussian}.
Thus $\HH\subsetneq\mathcal G_{\ZZ^*}$.
Their factor closures also differ, since the Gaussian system is nontrivial and disjoint from every member of $\HC$ by Theorem~\ref{A}.

\subsubsection{Generalized Chacon constructions}
There is a simple extension of the support calculation to rank-one maps with arbitrary cutting numbers $r_n\ge2$.
Suppose that spacers are inserted only in the internal gaps of each stack and that their numbers per gap lie in $\{0,\ldots,d\}$ for a fixed $d$.
This includes generalized Chacon maps with a single spacer placed in an arbitrary internal gap at each stage.
For weak limits in the spectral study of rank-one maps see also \cite{eld}.

Indeed, for each $n$ the limiting proportions $p_{n,j}$ of copies of tower $n$ followed by a gap of length $j$ exist as the enclosing tower grows.
A gap first introduced at stage $m\ge n$ occurs with frequency
\[
      \frac{\#\{\text{internal gaps of length }j\text{ at stage }m\}}
           {r_n r_{n+1}\cdots r_m}
\]
when counting all gaps of that length from that stage.
Summing in $m$ gives $p_{n,j}$, with $\sum_j p_{n,j}=1$ by telescoping.
On a copy with gap $j$, moving $h_n$ levels has the effect on the level index of moving back $j$ steps, apart from the bottom $d$ levels.
The same level approximation as above therefore gives, along any subsequence with $p_{n,j}\to p_j$ for every $j$,
\[
                   U_T^{h_n}\xrightarrow{\wot}\sum_{j=0}^d p_j U_T^{-j}.
\]
Thus all these systems are in $\CC\cap\HH$.
For a single spacer with a fixed cutting number $r\ge3$, the limit is
$((r-2)I+U_T^{-1})/(r-1)$.

\subsubsection{A proper factor with a Lebesgue spectral component}
The following example combines the real cocycle construction of Helson and Parry with the binary extension of Subsection~\ref{sec:covers}.
For a related construction of weakly mixing extensions with a Lebesgue component of even multiplicity see Ageev \cite[Theorem~4.7]{ageev}.

\begin{theorem}\label{proper}
For each three-cut map $T=T_e$ above there is a sequence of two-point extensions
\[
 (Y,L)\ \longrightarrow\ (W,S)\ \longrightarrow\ (X,T)
\]
in which all three systems are mildly mixing, $L,T\in\HH$ and
\[
 \HF_S=\pi^{-1}\BB_X\subsetneq\BB_W,\qquad
 S\in\CC\cap(\HC\setminus\HH),
\]
where $\pi:W\to X$ is the projection.
One may choose continuum many pairwise disjoint middle systems $S$.
\end{theorem}
\begin{proof}
Let $K=\bits$ with uniform measure.
The real cocycle theorem of Helson and Parry \cite{hp} provides $\varphi:X\to K$ such that the operator $g\mapsto(-1)^\varphi g\circ T$ has Lebesgue spectrum.
On $W=X\times K$ put
\[
 S(x,i)=(Tx,i+\varphi(x)),\qquad R(x,i)=(x,i+1).
\]
The even subspace for $R$ is the base and the odd subspace carries the indicated operator.
Consequently on the odd subspace all powers tend weakly to zero as $|n|\to\infty$, by the Riemann--Lebesgue lemma.
Any rigid vector therefore lies on the mildly mixing base.
All escaping limits take values in the base, and supports for base sets pull back, so $\HF_S=\pi^{-1}\BB_X$.
By \eqref{chacon}, with $m_n=h_n+1$,
\begin{equation}\label{Q}
 U_S^{m_n}\xrightarrow{\wot} Q=\tfrac14(I+U_S)(I+U_R).
\end{equation}
Thus $S\in\CC$.

We may use the construction of Theorem~\ref{cover} since $S$ is aperiodic.
In the notation of that proof the even limit in the new extension is $Q^*Q=(2I+U_S+U_S^{-1})(I+U_R)/8$, by \eqref{Q}.
Its diagonal mass in each row is $1/4$ since $T$ is aperiodic.
Thus the binary extension $L$ is support-generated with an odd weak limit $I/4$.

To check mild mixing, let $V$ be the weighted Koopman operator on the last odd subspace and suppose $V^{n_j}g\to g$ in norm.
Then $|g|$ is rigid on $S$ and hence constant.
If nonzero, normalize it to one.
Now $(Vg)\overline g$ is rigid on $S$ as well, since the signs cancel in $(V^{n_j}Vg)\overline{V^{n_j}g}$.
Thus $g$ is an eigenvector of $V$, which the weak limit $I/4$ excludes.
The even subspace is already mildly mixing.
Finally take one code per eventual-agreement class.
Any joining of two of the corresponding middle systems projects to the product on their disjoint bases.
It is absolutely continuous with respect to the product upstairs since the fibers are finite with full support.
That product is ergodic by weak mixing, so the joining equals it.
\end{proof}

\subsubsection{Countable products}
There is an elementary way to lose partial rigidity while staying in $\HH$.
\begin{proposition}
For any nontrivial mildly mixing $T\in\HH$, the countable independent power $T^{\times\mathbb N}$ is mildly mixing, lies in $\HH$ and is not partially rigid.
\end{proposition}
\begin{proof}
The coordinate supports pull back, so they generate the whole product.
Suppose a vector on the product is rigid along a sequence $(n_j)$ and pass to a subsequence with single-coordinate weak limit $P$.
By Lemma~\ref{strict}, $\|Pg\|_2<\|g\|_2$ for each nonzero centered $g$.
The weak limit on each finite power is $P^{\otimes k}$ by testing elementary tensors.
It fixes only constants.
To see this, decompose by constant and centered coordinates.
On every summand with a centered coordinate, already applying $P$ to that coordinate alone strictly decreases the norm of each nonzero vector, by expansion in an orthonormal basis of the other coordinates.
The remaining contractions cannot restore the norm.
Conditional expectations onto every finite subproduct of a rigid vector are thus constant, giving mild mixing.

If there were partial rigidity, choose a subsequence of a partial rigidity sequence along which the one-coordinate graph measures converge on rectangles to $q$.
This coupling has diagonal mass $\delta<1$, since $\delta=1$ gives rigidity.
The corresponding graph limit on $k$ coordinates is $q^{\otimes k}$, with diagonal mass $\delta^k$.
A partial rigidity constant $a>0$ on the product would force diagonal mass at least $a$ on every finite subproduct.
Indeed sum the partial rigidity inequalities over a finite partition and let the partitions refine to points.
This contradicts $\delta^k\to0$.
\end{proof}

In particular the countable independent power of Chacon belongs to $\HH\cap\Ch(\CC)$ and is mildly mixing without being partially rigid.

\subsection{Interval exchanges}\label{sec:iet}
All interval exchanges here are equipped with normalized Lebesgue measure.
Katok proved the failure of strong mixing for interval exchanges \cite{katok}.
The distinction between mild and light mixing enters already on three intervals.
For the joining dichotomy for three-interval exchanges and mild mixing in the linearly recurrent case see \cite{fhz,rob}.
Berk \cite[Theorems~1.1 and 1.2]{berk} recently proved spectral disjointness of every three-interval exchange from all strongly mixing systems and Furstenberg disjointness from all lightly mixing systems.
We use the finite Laurent polynomial limit from his spectral argument (see also \cite{eld}) to obtain the multiplier conclusion for $\LM^\perp$.

\subsubsection{Three intervals and integer towers}
The reduction to rotations also gives the result for a class of integer towers.

Let $R$ be an irrational circle rotation and $f$ a positive integer-valued step function with finitely many intervals of constancy.
Its integer tower is the transformation $T$ on pairs $(x,u)$, $0\le u<f(x)$, $u\in\ZZ$, which moves one level up until it sends the top level to $(Rx,0)$.
Use normalized Lebesgue times counting measure.
Put $f^{(q)}=\sum_{i=0}^{q-1} f\circ R^i$.

\begin{proposition}\label{ietbase}
All such towers and all three-interval exchanges belong to $\HH\cap\CC$.
In particular, each is a multiplier of $\LM^\perp$.
\end{proposition}
\begin{proof}
Along the continued-fraction denominators $q$ put $n_q=\lfloor q\int f\rfloor$.
The integers $D_q=f^{(q)}-n_q$ are uniformly bounded by the Denjoy--Koksma inequality \cite[Theorem~(3.1), p.~73]{dk}.
Pass to a subsequence with limiting probabilities $p_j$ for $D_q=j$.
Since $D_q\circ R-D_q=f\circ R^q-f\to0$ in measure, the level indicators converge weak-* to the corresponding constants by ergodicity.
Except on a set of measure tending to zero the new height is valid and
\[
                  T^{n_q}(x,u)=T^{-D_q(x)}(R^q x,u).
\]
Translation continuity on the finitely many height levels gives $U_T^{n_q}\to\sum_j p_jU_T^{-j}$ weakly.
The result follows from Lemma~\ref{finite}.

For the reversal permutation on lengths $a,b,c$ suppose first that $a<c$.
On $[0,a+b+c)$ the translations are $b+c,c-a,-a-b$.
Inducing on $[0,b+c)$ gives rotation by $c-a$ modulo $b+c$, with return time $2$ on $[0,a)$ and $1$ elsewhere.
Indeed points of the first interval visit the removed tail once before returning, and the tail is covered by these visits.
Rescale the base to unit length.
A rational rotation with this bounded integer roof yields a periodic map with a common period, by taking a common multiple of the finitely many possible return totals.
For $a>c$ reflect the interval, and for $a=c$ the square is the identity.
The other irreducible permutations give rotations.
A reducible three-interval exchange is a union of identity pieces and at most one rotation.
All these remaining cases are rigid, so belong to $\HH\cap\CC$.
The multiplier assertion follows from Theorem~\ref{A}.
\end{proof}

\subsubsection{A five-interval exchange and its triple correlations}
\begin{theorem}\label{iet}
Let $\alpha=[0;1,1,\overline{7}]$.
On $[0,2)$ with normalized Lebesgue measure, exchange the five consecutive intervals with endpoints
\[
 0,\quad 1/3,\quad 4/3,\quad 5/3,\quad 7/3-\alpha,\quad 2
\]
into the order $(5,3,1,4,2)$.
The resulting map $T$ is mildly mixing, belongs to $\HH\cap\CC$, and is Furstenberg disjoint from its inverse and from every three-interval exchange with normalized Lebesgue measure.
\end{theorem}
\begin{proof}
Let $R x=x+\alpha$ on $\TT$ and let $f$ take the successive values $1,3,2$ on the three equal thirds of $[0,1)$.
Consider the integer tower
\[
 X=\{(x,u):0\le u<f(x),\ u\in\ZZ\},\quad
 T(x,u)=
 \begin{cases}
 (x,u+1)&u+1<f(x),\\
 (Rx,0)&u+1=f(x).
 \end{cases}
\]
Its probability measure is half of Lebesgue measure times counting measure.
It is ergodic and aperiodic by inducing on the base.
Use the coordinate $x+2u/3$.
The non-top parts of levels zero and one form the single interval $[1/3,4/3)$ on which the transformation adds $2/3$.
On the top levels the only interior wrap occurs at $x=1-\alpha$ in level two, since $1/3<\alpha<2/3$.
The images of the five intervals start, in domain order, at
\[
              \alpha,\quad 1,\quad\alpha-1/3,\quad\alpha+1/3,\quad 0.
\]
This gives the claimed exchange.

\paragraph{Mild mixing.}
The points $b-i\alpha$ for $b\in\{0,1/3,2/3\}$ and $0\le i\le n+2$ are separated on the circle by at least $c/n$ for a fixed $c>0$.
For different indices this follows by multiplying the difference by three and using $\inf_{m\ge1}m\|m\alpha\|>0$.
Put $h=c/(3n)$ and
\[
 E_n=\bigcup_{i=1}^{\lfloor n/4\rfloor}
 [2/3-i\alpha-h,2/3-i\alpha)\pmod 1 .
\]
The lengths tend to $c/12$ and the symmetric difference with $RE_n$ has length at most $2h$.
Hence $\ind_{E_n}\to c/12$ weak-* by ergodicity.

For $x\in E_n$ compare the starts $(x,0)$ and $(x+h,0)$.
Exactly one jump of the roof is crossed by this shift among $R^ix$, $0\le i\le n+2$.
The jump is $-1$ and occurs by index $\lfloor n/4\rfloor$.
Since $f\le3$, both orbits have passed this column by time $n-1$ for large $n$.
Every later return time of the shifted start, up through the comparison, is one less.
Writing $\tau_h(x,u)=(x+h,u)$, we thus have
\[
 T^n\tau_h(x,0)=\tau_h T^{n+1}(x,0).
\]
If $g\circ T^{n_j}\to g$ in $L^2$, extend $g$ by zero to $\TT\times\{0,1,2\}$.
For $n=n_j$, on $E_n\times\{0\}$ we obtain in $L^2$
\[
 g\ \simeq\ g\circ\tau_h\ \simeq\ g\circ T^n\circ\tau_h
 =g\circ\tau_h\circ T^{n+1}\ \simeq\ g\circ T^{n+1}\ \simeq\ g\circ T .
\]
Here each difference tends to zero by translation continuity, rigidity and preservation of measure on the indicated domains.
Weak-* convergence gives $g=g\circ T$ on the base.
Apply this to $g\circ T^k$ for $k=1,2$ to get equality throughout the tower.
Ergodicity proves mild mixing.

\paragraph{The weak limits.}
Let $p/q$ run over convergents, put $\delta=q\alpha-p$, and write
\[
 D_q(x)=\sum_{\ell=0}^{q-1} f(R^\ell x)-2q.
\]
These integers are uniformly bounded by Denjoy--Koksma, as in Proposition~\ref{ietbase}.
Since $D_q\circ R-D_q=f\circ R^q-f\to0$ in measure, the pair $(D_q,D_q\circ R^q)$ is asymptotically invariant.
Along a subsequence let its distribution tend to $(w_{ij})$.
For every $i,j$ the corresponding level-set indicator converges weak-* to $w_{ij}$ by ergodicity of $R$.
This also holds after lifting to the tower.

Let $\mu$ be the tower measure.
The distributions under $\mu$ of $(z,T^{2q}z,T^{4q}z)$ converge on measurable rectangles to
\begin{equation}\label{triple}
 \sum_{i,j} w_{ij}\,(\Id,T^{-i},T^{-i-j})_*\mu .
\end{equation}
Indeed for $(x,u)=z$ on a pair level $(i,j)$ the last two entries are $T^{-i}(R^q x,u)$ and $T^{-i-j}(R^{2q}x,u)$ whenever the heights at these starts are valid.
The invalid set has measure $o(1)$, and translation continuity of the finitely many shifted tests gives \eqref{triple}.
Projecting onto the first two coordinates and applying Lemma~\ref{finite} proves $T\in\HH\cap\CC$.

\paragraph{The asymmetry.}
Choose the subsequence first so that $3\nmid q$, $\delta$ has constant sign, and $q|\delta|\to\eta>0$.
Consecutive denominators are coprime and bounded type gives the positive lower bound.
The tail of sevens gives $|\delta|<1/(7q)$ for large $q$.
For $b$ one of the three cuts and $0\le \ell<q$, the points $b-\ell p/q$ form an equally spaced grid of $3q$ points.
Replacing $p/q$ by $\alpha$ moves each of them in the same direction by at most $|\delta|$.
The jumps of $D_q$ are therefore more than $|\delta|$ apart.
There are $q$ jumps of size $+2$ and $2q$ of size $-1$.
For $\delta>0$ the difference $D_q(R^q x)-D_q(x)$ under circle measure thus has probabilities
\[
 \Pr(+2)=q|\delta|,\qquad \Pr(-1)=2q|\delta|,
 \qquad \Pr(0)=1-3q|\delta|.
\]
For $\delta<0$ reverse the signs.
The limiting distribution of $j-i$ is asymmetric, so $w_{ij}\ne w_{ji}$ for some $i,j$.

\paragraph{Disjointness from the inverse.}
We give the joining argument explicitly, in the spirit of the higher-order graph limits of \cite{fkl}.
Write $V=T^{-1}$.
The analogous triple limit for $V$, in its own powers, has weights $w_{ji}$ by reversing the triple.
The index pairs are unique almost surely by aperiodicity.

Take an ergodic joining $\lambda$ of $T,V$ and a subsequential triple limit for $T\times V$ under $\lambda$ at the same times.
Such a limit on rectangles exists, for instance by compact metrizable probability models, weak compactness and approximation using the fixed one-coordinate marginals.
Its two projected triples have the preceding laws.
Condition on any positive-probability choice of labels $(i,j)$ and $(i',j')$ in the two projections.
That event is invariant under the diagonal action on triples, so each of the three conditional one-time marginals equals $\lambda$ by ergodicity.
Thus $\lambda$ is invariant under
\[
 T^{-i}\times V^{-i'},\qquad T^{-i-j}\times V^{-i'-j'},\qquad T\times V .
\]
If the labels differ, these symmetries give invariance under $T^k\times\Id$ with $k\ne0$.
This forces the product since $T$ is totally ergodic.
If $\lambda$ were nonproduct, then the labels would agree almost surely and their distributions would coincide, contradicting asymmetry.
Ergodic decomposition proves $T\perp T^{-1}$.

\paragraph{Disjointness from three-interval exchanges.}
More generally suppose $V$ is reversible and has simple spectrum, with $J$ the Koopman operator of a reversing isomorphism.
For a joining operator $A:L^2(X)\to L^2(V)$ we have $A U_T=U_V A$.
Then $A^*JA$ is a Markov intertwiner from $T$ to its inverse and hence is zero on $L^2_0(X)$.
The closed space $K=\overline{A L^2_0(X)}$ is reducing for $U_V$ and closed under complex conjugation.
By simple spectrum $K=E_{U_V}(B)L^2(V)$ for a Borel set $B$ in the circle.
Complex conjugation and $J$ both take this space onto $E_{U_V}(\overline B)L^2(V)$, where $\overline B=\{\bar z:z\in B\}$.
Thus $JK=K$, while $A^*JA=0$ on centered functions gives $JK\perp K$.
Hence $K=0$ and the joining is product.

Every ergodic three-interval exchange is a rotation or has the reversal permutation, so reflection conjugates it to its inverse.
Simple spectrum is due to Berth\'e, Chekhova and Ferenczi \cite{bcf}.

For completeness, a reducible three-interval exchange is a disjoint union of rotations and identity maps, hence has discrete spectrum.
An exchange with reversal permutation and successive lengths $a,b,c$ is the first-return map of rotation by $b+c$ on the circle of length $a+2b+c$ to $[0,a+b+c)$.
The inducing times are $1,2,1$.
It is therefore ergodic or periodic according as the rotation is irrational or rational.
The other irreducible permutations give rotations.
This accounts for the nonergodic cases as well, since weak mixing gives disjointness from systems of discrete spectrum.
\end{proof}

The same conclusion concerning three-interval exchanges applies to the three systems in Theorem~\ref{proper}.
Reversing the towers of $T_e$ gives the construction with every spacer choice reversed.
Thus $T_e^{-1}$ is isomorphic to $T_{1-e}$ and is disjoint from $T_e$.
The finite-fiber argument at the end of Theorem~\ref{proper} lifts inverse disjointness to $S$ and $L$.
Apply the reversible simple-spectrum argument above to each.

\subsection{Special flows and partial rigidity}\label{sec:flows}

Recall that $\PP$ denotes the class of partially rigid systems.
The countable independent power of Chacon in Subsection~\ref{sec:chacon} belongs to $\Ch(\CC)\subseteq\Ch(\PP)$ even though it is not partially rigid.
We now construct a support-generated time-one map disjoint from every member of $\Ch(\PP)$.

\begin{theorem}\label{thm:main}
For any irrational $\alpha$, let $(F_t)_{t\in\RR}$ be the special flow over $Rx=x+\alpha$ on $\TT$ with roof $f(x)=1/2+\{x\}$.
Its time-one map $Z=F_1$ is support-generated and
\[
             \PP\subseteq M(\{Z\}^\perp).
\]
Consequently $Z\perp\Ch(\PP)$, hence also $Z\perp\Ch(\CC)$, and $Z$ is mildly mixing.
\end{theorem}

Here $Z\perp\mathcal A$ abbreviates $Z\in\mathcal A^\perp$.
We write $q_X$ for a limiting self-joining of $X$, that is, a limit on rectangles of $(\Id,T^{n_j})_*\mu$ with $n_j\to+\infty$.
All coordinate limits of a joining will be taken along a common subsequence.
\begin{lemma}\label{lem:components}
If $X$ is partially rigid then almost every ergodic component is partially rigid, with a sequence that may depend on the component.
\end{lemma}
\begin{proof}
Fix a partial rigidity sequence $(n_j)$ with constant $a>0$ for $(X,\mu,T)$.
Write $\mu=\int\mu_c\,d\pi(c)$, take increasing finite separating partitions $\mathcal A_k$ and let
\[
 d_{j,k}(c)=\sum_{A\in\mathcal A_k}\mu_c(A\cap T^{-n_j}A).
\]
For any measurable set $E$ of labels, partial rigidity applied to each atom intersected with the invariant preimage of $E$ gives
$\liminf_j\int_E d_{j,k}\,d\pi\ge a\pi(E)$.
Reverse Fatou and $0\le d_{j,k}\le1$ give $\limsup_j d_{j,k}(c)\ge a$ almost everywhere, simultaneously for all $k$.
For each such $c$ choose increasing $j_k$ with $d_{j_k,k}(c)>a/2$ and pass to a subsequential limiting self-joining on that component.
Every coarser partition has coincidence probability at least $a/2$ in the limit.
The decreasing intersection of these coincidence sets is the diagonal, so it has mass at least $a/2$.
By ergodicity the restriction of the joining to the diagonal is a scalar multiple of $\Delta_{\mu_c}$.
\end{proof}

\subsubsection{A disjointness criterion for joinings of partially rigid systems}
Let $Z=(Z,\nu,F_1)$ be the time-one map of a weakly mixing probability flow $(F_t)$.
Thus every nonzero $F_s$ is ergodic.
For a signed measure use $\|\xi\|_{\TV}=\sup_{|H|\le1}|\int H\,d\xi|$.

\begin{proposition}\label{prop:criterion}
Suppose every limiting self-joining $q_Z$ along positive times tending to infinity satisfies
\begin{equation}\label{eq:tv}
 \|(\Id\times F_s)_*q_Z-q_Z\|_{\TV}\longrightarrow0
 \qquad (s\to0).
\end{equation}
Then $\PP\subseteq\mk$.
\end{proposition}

\begin{proof}
Take $X\in\PP$, $Y\perp Z$, and any joining $\lambda$ of $X,Y,Z$.
Its $YZ$-marginal is the product.
It suffices to treat ergodic $\lambda$ with $X$ partially rigid and the $YZ$-marginal a product.
Indeed, the projections of the ergodic components give the ergodic decompositions of the projected measures.
By Lemma~\ref{lem:components} their $X$-marginals are almost surely partially rigid.
The ergodic components of the $YZ$ product are the products of the components of $Y$ with $\nu$, since $Z$ is weakly mixing.
Thus the two required properties hold on almost every component, and the $Z$-marginal is always $\nu$ up to a null set.

Assume $\lambda$ ergodic and let $q$ be a limiting self-joining of the full system $(X\times Y\times Z,\lambda)$ along a partial rigidity sequence of $X$ with constant $a>0$.
Denote the two copies by $(x,y,z)$ and $(x',y',z')$.
Use $q_X,q_Y,q_Z$ for the coordinate limits.
Write $K_Y(y,dy')$, $K_Z(z,dz')$ for the corresponding forward transition kernels.
The limit on a factor restricts to that factor, both forwards and backwards.
Indeed, before taking the limit a test function of the future factor coordinate pulled back to the present depends only on the present factor coordinate.
The same statement holds for the inverse powers.
The product factor $Y\times Z$ has product limiting operator, by testing on elementary tensors.
It follows that
\begin{align}
 q(x=x'\mid x',y',z')&\ge a,\label{eq:diagonal}\\
 q(dy',dz'\mid x,y,z)&=K_Y(y,dy')K_Z(z,dz').\label{eq:product}
\end{align}
For \eqref{eq:diagonal}, the conditional distribution of $x$ is the reverse kernel of $q_X$ at $x'$, which dominates $a\delta_{x'}$.

Let $\gamma$ be the law of $(x,y',z')$ under $q$.
For every measurable $D$,
\[
 \gamma(D)\ge q\{x=x',\ (x',y',z')\in D\}\ge a\lambda(D).
\]
Write $V_s(x,y,z)=(x,y,F_sz)$.
Disintegrate $\lambda$ as $\lambda_{y,z}(dx)\,d\mu_Y(y)\,d\nu(z)$.
By \eqref{eq:product}, $\gamma$ is the projection onto $(x,y',z')$ of
\[
 \lambda_{y,z}(dx)\,q_Y(dy,dy')\,q_Z(dz,dz').
\]
Thus total variation contracts under the same fixed kernel and projection, giving
\begin{equation}\label{eq:cont}
 \|(V_s)_*\gamma-\gamma\|_{\TV}
 \le\|(\Id\times F_s)_*q_Z-q_Z\|_{\TV}\longrightarrow0.
\end{equation}

If $\lambda\ne\lambda_{XY}\otimes\nu$, the probabilities $\lambda_s=(V_s)_*\lambda$ are pairwise distinct.
Indeed, an equality at two different times would give invariance under $V_t$ for some $t\ne0$.
By ergodicity of $F_t$, this forces the conditional expectation of every $XY$ observable given $z$ to be constant.
The $\lambda_s$ are ergodic for the same transformation, so they are pairwise singular.
For distinct $s_j\to0$ take disjoint measurable sets $D_j$ with $\lambda_{s_j}(D_j)=1$.
Then $(V_{s_j})_*\gamma(D_j)\ge a$, whence $\gamma(D_j)\ge a/2$ for all large $j$ by \eqref{eq:cont}.
This contradicts finiteness of $\gamma$.
\end{proof}

\subsubsection{The shear of the linear roof}
We now verify \eqref{eq:tv} for every irrational $\alpha$.
Use the suspension coordinates
\[
 Z=\{(x,u):x\in[0,1),\ 0\le u<f(x)\},\qquad
 d\nu=dx\,du,\qquad f(x)=\tfrac12+x.
\]
The measure is normalized since $\int f=1$.
Write $f^{(m)}(x)=\sum_{i=0}^{m-1}f(R^ix)$ for $m>0$.
If $M$ roof crossings have occurred by time $t>0$, then
\[
 F_t(x,u)=(R^M x,u+t-f^{(M)}(x)).
\]
Weak mixing is classical for this roof \cite{fl,kan} and also follows from the calculation leading to \eqref{eq:avg} below.

\begin{lemma}\label{lem:shear}
For every escaping positive-time limit $q_Z$ and $|s|\le 1$,
\[
 \|(\Id\times F_s)_*q_Z-q_Z\|_{\TV}\le 6|s|.
\]
\end{lemma}

\begin{proof}
Fix $s$ and put $h=s/n$.
For $z=(x,u)$ write
\[
 F_{n-s}z=(R^M x,v),\qquad M=M_{n-s}(z).
\]
We have $M\le 2n+6$ since $f\ge1/2$, and $M/n\to1$ almost everywhere by the ergodic theorem and $\int f=1$.
Translate the starting point horizontally by $h$, writing $\tau_h z=(x+h,u)$ in the plane.
The area of the symmetric difference between the suspension domain and its translate is $o(1)$.
In particular we may discard points for which $\tau_h z$ leaves the domain at a cost $o(1)$.

Exclude also the $x$ for which any $R^ix$, $0\le i\le2n+6$, crosses the cut at $0$ on translation by $h$.
This removes suspension measure at most
\[
 \tfrac32(2n+7)|h|=3|s|+o(1).
\]
Elsewhere $f^{(M)}(x+h)=f^{(M)}(x)+Mh$ and the candidate endpoint after $M$ crossings is
\begin{equation}\label{eq:endpoint}
 (R^M x+h,\ v+s-Mh).
\end{equation}
Here $s-Mh\to0$ in measure.
The candidate is the true $F_n(\tau_h z)$ whenever its height lies between zero and the new roof.
The extra exceptional measure is $o(1)$.
Indeed $F_{n-s}z$ has law $\nu$, so its height is within $\varepsilon$ of the floor or roof on a set of measure at most $2\varepsilon$.
Off this set it suffices that $|s-Mh|+|h|<\varepsilon$.
First let $n\to\infty$ and then $\varepsilon\downarrow0$.

For continuous $H$ of norm at most one on the square of the compact ambient rectangle, change variables by $\tau_h$ in the integral of $H(z,F_n z)$.
The lost area is $o(1)$.
By \eqref{eq:endpoint} and uniform continuity, outside the exceptional set the difference from $H(z,F_{n-s}z)$ tends to zero in measure.
The integrands differ by at most two on the exceptional set.
Hence
\[
 \limsup_{n\to\infty}\left|\int H(z,F_nz)\,d\nu
       -\int H(z,F_{n-s}z)\,d\nu\right|\le6|s|.
\]
Along a subsequence defining $q_Z$ the second integral converges to $\int H(z,F_{-s}z')\,dq_Z$.
This follows first for products of continuous functions by rectangle convergence, then by uniform approximation.
Regularity of finite Borel measures on the compact rectangle lets us take the supremum over continuous tests to obtain the total variation bound.
Replace $s$ by $-s$.
\end{proof}

\subsubsection{Support generation from a single weak limit}
Let $q$ range over the continued-fraction denominators of $\alpha$ and put $g_q=f^{(q)}-q$.
We give the weak-limit calculation for this example directly.
A general special-flow criterion appears in \cite[Proposition 3.7]{fkl}.

For a convergent $p/q$ the points $x+ip/q$, $0\le i<q$, form a translated grid.
Their fractional parts sum to $(q-1)/2+\{qx\}$.
Replacing $p/q$ by $\alpha$ shifts these points in a common direction by less than $1/q$, with sum of absolute displacements below $1/2$.
At most one point crosses the cut.
Consequently $|g_q|\le2$.
On each of its at most $q$ continuity intervals, $g_q$ has slope $q$.
Thus $(g_q)_*dx$ has density at most one.
Pass to a subsequence on which these distributions converge weakly to a probability $\sigma$ on $[-2,2]$.
It is dominated by Lebesgue measure.

The joint laws of $(x,g_q(x))$ converge to $dx\otimes\sigma$.
Indeed, $g_q(Rx)-g_q(x)=f(R^q x)-f(x)\to0$ in $L^1$, so every limiting law is invariant under $R\times\Id$.
Ergodicity of the rotation forces the claimed product.
Equivalently, for each continuous test of the second coordinate the resulting weighted first marginal has invariant density, hence constant density.

Adjoining the height $u$ and restricting to $0\le u<f(x)$ gives joint limit $\nu\otimes\sigma$, by the null boundary of this domain.
Except on a set of measure $o(1)$ we have $u<f(R^q x)$ and
\[
 F_q(x,u)=F_{-g_q(x)}(R^q x,u).
\]
As $R^q x\to x$ on the circle and the bounded-time suspension maps are continuous away from the base cuts and roof crossing boundaries, the joint graph laws converge to the law of $(z,F_{-t}z)$ under $d\nu(z)d\sigma(t)$.
For fixed $t$ the boundaries are null, since only finitely many crossings can occur for $|t|\le2$.
Approximation by continuous functions using the common marginals gives
\begin{equation}\label{eq:avg}
 U_Z^q\ \xrightarrow{\wot}\ P=\int U_{F_{-t}}\,d\sigma(t).
\end{equation}
This also proves weak mixing.
The flow is ergodic since the base is ergodic.
A nonzero flow eigenfrequency would give a unit-modulus scalar limit on its eigenfunction on the left of \eqref{eq:avg}, whereas the corresponding Fourier coefficient of $\sigma$ has modulus strictly less than one.
Absence of nonconstant flow eigenfunctions implies weak mixing of every nonzero time map by the spectral theorem.

We isolate the support argument for use with other roofs.

\begin{lemma}\label{box}
Let $(F_t)$ be a special flow over an aperiodic base $R$ with measurable roof $m\le f\le M$, $m>0$.
If a time map $Z$ has an escaping weak limit
\[
                         P=\int U_{F_{-t}}\,d\tau(t)
\]
with $\tau$ a compactly supported probability on $\RR$, then $Z$ is support-generated.
The supports from $P$ alone suffice.
\end{lemma}
\begin{proof}
Let $b=\min\supp\tau$, $L=\max\supp\tau-b$, and $K=\supp\tau-b\subseteq[0,L]$.
Let $\DD=\sigma(\{P\ind_A>0\}:A\in\BB_Z)$.
Since the flow commutes with $P$, $\DD$ is invariant under every $F_t$.
Thus supports of $P_0=U_{F_b}P$ also belong to $\DD$.

Partition the base into countably many Borel sets $C$ with $C\cap R^j C=\varnothing$ for $1\le|j|\le\lceil 2(L+M+1)/m\rceil$, using aperiodicity as in Lemma~\ref{finite}.
The map
\[
 \Phi(x,v)=F_v(x,0)
\]
is injective on $C\times(-L-M-1,L+M+1)$ since each base crossing costs at least $m$.
Fix a Borel $D\subseteq C$ and $0<d<m$.
For $A=\Phi(D\times(0,d))$ the positivity set of $P_0\ind_A$ is
\[
 B=\Phi\bigl(D\times((0,d)+K)\bigr).
\]
Indeed for $z=\Phi(x,v)$ in the indicated set, the acceptable parameters $t-b$ in $K$ are those in the open interval $(v-d,v)$.
This interval has positive translated measure as soon as it meets $K$.
Conversely every positive contribution puts $z$ in this set.
As $K$ contains $0,L$ and lies between them,
\[
 ((0,d)+K)\cap((0,d)+K-L)=(0,d).
\]
Injectivity in the box yields $A=B\cap F_{-L}B\in\DD$.
Flow translates give all interval rectangles in the box.
Restricting to $0\le v<f(x)$ and using the countable partition of the base gives $\DD=\BB_Z$ modulo null sets.
\end{proof}

In particular \eqref{eq:avg} gives $Z\in\HH$ for the linear roof.
\paragraph{Completion of the proof.}
Lemma~\ref{lem:shear} and Proposition~\ref{prop:criterion} give $\PP\subseteq\mk$.
Starting with the one-point system, induction gives disjointness from every finite joining of systems in $\PP$.
A joining with a countable joining is a product if all its finite-coordinate projections with $Z$ are products, by a monotone class argument.
Disjointness passes to factors by relatively independent lifting.
Factors of countable joinings of members of $\PP$ form $\Ch(\PP)$, since any joining of factors lifts to a joining of the extensions by conditional independent sampling over the prescribed joining.
Since rigid systems are partially rigid, there is no nontrivial rigid factor of $Z$.
This proves Theorem~\ref{thm:main}.
\hfill$\square$

\subsubsection{An alternative argument for rotations of bounded type}
When $\alpha$ has bounded partial quotients, the finite-extension joining property gives a second proof of $\PP\subseteq\mk$ in Theorem~\ref{thm:main}.

\begin{proposition}\label{prop:fej}
Let $Z$ be weakly mixing and not partially rigid.
Suppose that for every ergodic system $V$, every nonproduct ergodic joining of $Z,V$ has finite conditional supports in $Z$ over $V$.
Then $\PP\subseteq\mk$.
\end{proposition}
\begin{proof}
Every escaping limiting self-joining of $Z$ has nonatomic forward conditional measures almost everywhere.
Otherwise write $K(z,\cdot)$ for its forward kernel and take two independent draws from it conditionally on $z$.
The resulting coupling has diagonal mass
\[
 \int\sum_{u} K(z,\{u\})^2\,d\nu(z)>0,
\]
where the sum runs over the atoms.
Its operator is the product of the limiting operator and its adjoint, hence another escaping weak limit by iterated differences.
By ergodicity a positive diagonal part gives partial rigidity, a contradiction.

As in Proposition~\ref{prop:criterion}, reduce to an ergodic joining $\lambda$ of $X,Y,Z$ with $X$ partially rigid and $Y,Z$ independent.
If $\lambda$ is not a product over the partition $XY$ and $Z$, its conditional measures $\lambda_{x,y}$ in $Z$ are finitely supported.
Let $D=\{(x,y,z):\lambda_{x,y}(\{z\})>0\}$.
This is a measurable set of full measure with at most countable sections, using a Borel kernel version.
For the limiting two-copy joining $q$ in that proof, $q(x'=x)\ge a$.
On this event $(x,y',z')\in D$ almost surely.
Yet by \eqref{eq:product}, given $(x,y,z)$, the law of $(y',z')$ is the product of $K_Y(y,\cdot)$ and the nonatomic kernel $K_Z(z,\cdot)$.
It assigns zero mass to $\{(y',z'):(x,y',z')\in D\}$.
This is a contradiction.
\end{proof}

For $\alpha$ of bounded type, Corollary 6.1 and Theorem 7.1 of the author-hosted version of \cite{fl} give the finite-extension joining property of the flow and its absence of partial rigidity.
The roof is positive, bounded below by $1/2$, piecewise absolutely continuous and has a single jump of size one.
Partial rigidity of the time-one map would immediately give partial rigidity of the flow.
To pass the joining property to time one, take an ergodic joining $\xi$ of $F_1$ with $V$.
Suspend the joining under the constant roof one and map
\[
 (z,v,s)\longmapsto (F_s z,[v,s]),\qquad 0\le s<1.
\]
This is an ergodic joining of the original flow with the unit suspension of $V$.
The conditional law above $[v,s]$ is $(F_s)_*\xi_v$.
The product and finite-extension alternatives therefore descend to $\xi$, by undoing $F_s$.
This verifies the hypotheses of Proposition~\ref{prop:fej} independently of the shear estimate for this subclass.

\subsubsection{Further examples from special flows}

The weak-limit argument leading to \eqref{eq:avg} gives support generation at every nonzero time for a wider family of special flows.
We state the criterion in terms of Birkhoff sums to separate its use from the shear estimate of Lemma~\ref{lem:shear}.

\begin{proposition}\label{flowgeneral}
Let $R$ be an ergodic translation on a positive-dimensional torus with Haar probability $\lambda$.
Let $f$ be bounded above and bounded away from zero, positive and continuous almost everywhere.
Put $a=\int f\,d\lambda$.
Suppose $q_j\to+\infty$ are integers such that $R^{q_j}\to\Id$ uniformly and
\[
                  \sup_j\|f^{(q_j)}-q_j a\|_\infty<\infty .
\]
Then every nonzero time map of the special flow under $f$ belongs to $\HH$.
If the essential ranges of $f^{(q_j)}$ have uniformly bounded finite cardinality, all these maps belong to $\CC$ as well.
\end{proposition}
\begin{proof}
Fix $t\ne0$ and let $n_j$ be the nearest integer to $q_j a/t$.
Pass to a subsequence on which the laws of $D_j=f^{(q_j)}-n_jt$ converge to a compactly supported probability $\tau$.
The identity $D_j\circ R-D_j=f\circ R^{q_j}-f$ gives convergence of the difference to zero in measure.
Exactly as in the proof of \eqref{eq:avg}, the limiting joint law of the starting point and $D_j$ is the product of the suspension probability and $\tau$.
Indeed one first gets the product with Haar measure by ergodicity, then takes the product with bounded vertical Lebesgue measure and restricts to the suspension, normalizing by $a$.
Off a set of measure tending to zero we have
\[
             F_{n_jt}(x,u)=F_{-D_j(x)}(R^{q_j}x,u).
\]
For bounded times only a bounded number of roof crossings is possible.
The discontinuities of the right-hand evaluation map lie over translates of the null discontinuity set of $f$ or on crossing boundaries of vertical measure zero for each fixed time.
Thus the limit is $\int U_{F_{-s}}\,d\tau(s)$.
Lemma~\ref{box} applies.
In the finite case the same cardinality bound holds for $\supp\tau$, as is seen by testing disjoint neighborhoods of distinct support points.
\end{proof}

\paragraph{Step roofs and translation surfaces.}
For every positive finite step roof over an irrational circle rotation the two conclusions apply.
Indeed, along continued-fraction denominators the discrepancy in the number of visits to each interval is bounded by Denjoy--Koksma.
Each visit count therefore has only a bounded number of possible integer values, uniformly in the denominator.
This applies even when the heights are rationally independent.

For an explicit mildly mixing example take $\alpha=(\sqrt5-1)/2$ and
\[
           f=1+\sqrt2\,\ind_{[0,1/2)}+\sqrt3\,\ind_{[0,1-\alpha)}.
\]
The rotation is of bounded type, $1/2\in(\mathbb Q+\mathbb Q\alpha)\setminus(\ZZ+\ZZ\alpha)$ and $1,\sqrt2,\sqrt3$ are linearly independent over $\mathbb Q(\sqrt5)$.
Hence the flow is mildly mixing by Fr\k{a}czek \cite[Proposition~12]{frac}.
Every nonzero time map is mildly mixing, since rigidity along integer powers of such a map would give a rigid vector along escaping real times.

In fact, in each stratum of Abelian differentials of genus at least two there is a dense family for which \emph{all} nonzero time maps of the vertical flow are mildly mixing members of $\HH\cap\CC$.
To see this, use the family constructed in the proof of \cite[Theorem~16]{frac}.
The reduction there and in the proof of \cite[Corollary~13]{frac} represents the mildly mixing vertical flows by special flows over irrational rotations under finite step roofs, up to a constant change of time.
The preceding calculation applies to each such representation.

\paragraph{Two-dimensional rotations.}
Consider the examples of Fr\k{a}czek and Lema\'nczyk \cite[Theorem~8.2 and the subsequent example]{fl2}.
Let $1,\alpha,\beta$ be rationally independent, with both rotation numbers of bounded type and infinitely many common continued-fraction denominators.
For $R(x,y)=(x+\alpha,y+\beta)$ take
\[
                          f(x,y)=1+\{x\}+\sqrt2\,\{y\}.
\]
The cited theorem gives mild mixing of the flow and absence of partial rigidity.
Along the common denominators, Denjoy--Koksma in each coordinate gives the required uniform bound.
Thus every nonzero time map is mildly mixing and support-generated, and none is partially rigid.

For clarity, the choice of parameters in \cite{fl2}, attributed there to M.~Keane, uses the Thue--Morse word on $\{1,2\}$ as the partial quotients of $\alpha$ and takes $\beta=\{1/\alpha\}$.
The word is not eventually periodic and has arbitrarily long palindromic prefixes.
Thus $\alpha$ is nonquadratic, giving the requisite independence.
Deleting the first or the last letter of a palindromic prefix gives reversed words.
Their continuants agree, which gives the common denominators.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\section{The scope of the duality}\label{sec:scope}

\subsection{Prescribing ultrafilters}
Let $G$ again be a countably infinite abelian group and fix a nonempty family $\UU\subseteq G^*$.
By Theorem~\ref{B}, requiring $P_X^p=\Theta_X$ for all $p\in\UU$ cannot characterize light mixing.
The proof of Theorem~\ref{A} uses only positivity improvement, a condition we can impose separately at each~$p$.

We call $X$ \emph{$\UU$-lightly mixing} if $P_X^p$ is positivity improving for every $p\in\UU$.
Equivalently, for any two positive-measure sets the correlation has a positive $p$-limit for each $p\in\UU$.
The positive lower bound can depend on $p$.
For related approaches via families of return times see \cite{kuang,fmz}.

Let $\LM_\UU$ denote the class of $\UU$-lightly mixing systems, put $\HF_X(\UU)=\bigvee_{p\in\UU}\HF_X(p)$ and let $\HH_\UU$ be the class of systems for which $\HF_X(\UU)=\BB_X$.
The idempotence proof used the adjoint of $P_X^p$ only on an invariant factor, so it does not require $-p\in\UU$.
The single-limit statement of Theorem~\ref{th:main} gives the finite induction for any such family.
Consequently
\[
 \LM_\UU=\HH_\UU^\perp=\overline{\HH_\UU}^{\,\perp},\qquad
 \overline{\HH_\UU}\subseteq
 \bigcap_{Z\in\LM_\UU}M(\{Z\}^\perp)
 \subseteq M(\LM_\UU^\perp).
\]
As before, $\HF_X(\UU)$ is the maximal $\HH_\UU$-factor, is trivial exactly for $\LM_\UU$, and the bar denotes the characteristic class obtained by taking factors.

\subsection{Beyond abelian groups}
For an arbitrary countably infinite group, conjugation by a Koopman operator permutes the escaping limits.
Thus the full support algebra is invariant even though a single limit may fail to commute with the action.
Proposition~\ref{intrinsic} still holds, using the full algebra in place of $\HF_X(p)$ in the adjoint argument.
The same observation applies to any conjugation-invariant family of free ultrafilters.

The unrestricted duality of Theorem~\ref{A} extends to every group $G$ with a finite-index abelian subgroup $H$.
Indeed, let $g_n\to\infty$ in $G$ and suppose that $U_X^{g_n}$ converges weakly to $P$.
Passing to a subsequence in a single coset, write $g_n=g h_n$ with $g$ fixed and $h_n\to\infty$ in $H$.
With our convention $U_X^{g_n}=U_X^{h_n}U_X^g$, so $P=P_H U_X^g$ for an escaping limit $P_H$ of the restricted action.
Since $U_X^g$ permutes indicators, $P$ and $P_H$ give the same collection of supports.
Conversely, every escaping limit on $H$ is one on $G$.
Thus the two support factors coincide, and light mixing passes in both directions.
Applying Theorem~\ref{th:main} to the restricted action gives the relative independence assertion for the full support factor of the $G$-action.
The proof of Theorem~\ref{A} then applies to the original $G$-joinings.

The duality can fail even for a solvable group.
Let $G$ be the group of affine bijections $x\mapsto ax+b$ of $\mathbb Q$, and let $G$ permute the coordinates of independent fair signs on $\{-1,1\}^{\mathbb Q}$.
Every coordinate stabilizer is infinite.
A free ultrafilter on that stabilizer fixes the corresponding coordinate indicators, so this system is support-generated.
Its quotient by simultaneous sign reversal is nontrivial and strongly mixing.
Indeed the centered Walsh basis of the quotient consists of products of coordinates over nonempty finite sets of even cardinality.
The setwise stabilizer of any such set is finite, since an affine map is determined by the images of two different points.
Matrix coefficients between basis vectors thus vanish off finite sets.
By density this proves strong mixing.
The quotient is therefore a nontrivial lightly mixing factor of a support-generated system, so these two systems cannot be disjoint.

\appendix
\section{Mild mixing without light mixing for abelian groups}
\label{sec:mild-abelian}

\begin{proposition}\label{prop:mild-abelian}
Every countably infinite abelian group $G$ admits a mildly mixing action on a standard probability space for which there are sets $A,B$ of positive measure with
\[
 \mu(T^g A\cap B)=0 \quad\text{for infinitely many }g\in G.
\]
\end{proposition}

\begin{proof}
We use the formulation of mild mixing in terms of rigid vectors.
If $g_n$ leaves every finite subset of the group and $f\circ T^{g_n}\to f$ in $L^2$, then $f$ must be constant.

\paragraph{Passing from a subgroup to the group.}
Suppose $H\le G$ has an action $S$ on $(X,\mu)$ as in the proposition.
Choose a section $s:G/H\to G$ and give $X^{G/H}$ product measure.
The coinduced action is given by
\[
 (T^g x)_{i+\bar g}=S^{g+s(i)-s(i+\bar g)}x_i,
 \qquad \bar g=g+H.
\]
On restriction to $H$ this is the diagonal action, so the two sets can be pulled back from any one coordinate.
If $\bar g_n$ escapes to infinity, correlations converge to products along $g_n$ by independence on disjoint sets of coordinates and approximation by cylinder functions.
Otherwise pass to a subsequence in one coset.
A vector rigid along this subsequence is rigid along differences of pairs of terms chosen to escape to infinity in $H$.
Such pairs exist since $g_n$ escapes in $G$.

For clarity, the diagonal $H$-action on the product is mildly mixing.
Indeed, pass along a proposed rigidity sequence to a one-coordinate weak operator limit $P$.
On every nonzero centered $v$ one has $\|Pv\|<\|v\|$, since equality would give strong convergence on $v$ and then rigidity along escaping differences.
On a finite subproduct the weak limit is the corresponding tensor power of $P$, by testing elementary tensors.
This fixes only constants.
Decompose each coordinate into constants and centered functions.
On a tensor summand with a centered coordinate, applying $P$ to that coordinate already decreases the norm of every nonzero vector, by expansion in an orthonormal basis in the remaining coordinates.
The other contractions cannot restore the norm.
Thus conditional expectations of a rigid vector onto all finite subproducts are constant, as required.

\paragraph{An infinite cyclic subgroup.}
Use the classical three-cut Chacon transformation $S$ of Subsection~\ref{sec:chacon}, which is mildly mixing.
Choose a tower level $A$ of measure less than $1/2$ and take $B$ to be the complement of $A\cup S^{-1}A$.
For every later tower height $h_m$, adjacent copies of tower $m$ in any higher tower are separated by zero or one spacer.
Thus $S^{h_m}A\subseteq A\cup S^{-1}A$ modulo null sets.
Indeed the image lies either in the corresponding level of the next copy or one step before it, and the last copy in tower $m+k$ has relative weight $3^{-k}$.

\paragraph{The torsion case.}
Every infinite abelian torsion group contains either an infinite direct sum of cyclic groups of prime orders or a Pr\"ufer $p$-group.
Indeed, if infinitely many primes occur, take an element of each prime order.
Otherwise there is an infinite $p$-primary subgroup for some $p$.
If its subgroup killed by $p$ is infinite, take an infinite linearly independent family over $\mathbb F_p$.
If it is finite, the subgroups killed by $p^k$ are all finite by induction, so the orders are unbounded.
The finitely branching tree of chains of elements of successive orders $p,p^2,\ldots$, with each element $p$ times the next, then has an infinite path.

By the subgroup argument we may work in one of the two indicated groups $H$.
We build an increasing exhaustion by finite subgroups $H_n$.
In the direct sum start with the first two summands as $H_0$, and add arbitrarily long finite blocks of summands.
In the Pr\"ufer case start with a cyclic subgroup of order at least four and increase the orders by arbitrarily large factors.
Let $F_0$ consist of the initial coordinate generators or a single initial cyclic generator, respectively.
Choose $t\in H_0$ outside $D_0=\{0\}\cup F_0\cup(-F_0)$.
In the direct sum one may take the sum of the first two generators.

Start with the regular action of $H_0$ on $X_0=H_0$.
At each stage we identify $X_n=X_{n-1}\times Q$ with $H_n$, where $Q=H_n/H_{n-1}$ has order $N$.
All finite sets carry uniform measure.
The identifications will make the regular action extend the preceding one, with old elements leaving the new coordinate fixed.
This defines a probability-preserving action on the infinite product, with $H_n$ acting on $X_n$ and fixing later coordinates.
It is ergodic because the conditional expectation of an invariant function onto each finite prefix is invariant under a transitive action.

Write $e_1,\ldots,e_J$ for the generators introduced before stage $n$, including $F_0$.
In the direct sum use the natural section $s:Q\to H_n$ and add the coordinate generators of the new block.
In the Pr\"ufer case take a new generator $e_{J+1}$ with $Ne_{J+1}=e_J$ and take $s(i)=ie_{J+1}$ for $0\le i<N$.
With $x\in X_{n-1}$ viewed as an element of $H_{n-1}$, use the bijection
\[
 (x,i)\longmapsto x+s(i)+b_i,\qquad b_i\in H_{n-1}.
\]
Hence $g=u+s(k)$, $u\in H_{n-1}$, moves the last coordinate from $i$ to $i+k$ and translates the preceding prefix by
\begin{equation}\label{eq:torsion-motion}
 u+c_k(i)+b_i-b_{i+k},\qquad
 c_k(i)=s(k)+s(i)-s(i+k).
\end{equation}
The carry $c_k(i)$ is zero in the direct sum and belongs to $\{0,e_J\}$ in the Pr\"ufer case.

Allow nonzero $b_i$ only on a subset $I\subset Q$ with $|I|\ge N/4$ and no two points differing by a quotient generator.
In the direct sum properly color each cyclic coordinate with three colors, add the colors modulo three, and take the largest color class.
In the Pr\"ufer case take every other index among $1,\ldots,N-2$, so neither endpoint is used.
Choose each $b_i$ in $\{0,e_1,\ldots,e_J\}$.
By \eqref{eq:torsion-motion} a new generator moves the preceding prefix by zero or by a signed old generator, including at the wraparound where both labels are zero in the Pr\"ufer case.
Inductively, each generator and its negative change the initial coordinate by an element of $D_0$.
The cylinders $x_0=0$ and $x_0=t$ therefore witness the required failure of light mixing.

\paragraph{Choosing the labels to ensure mild mixing.}
Put $\eta_j=2^{-j-1}$ for $j\ge1$.
We choose the block size and labels so that for every $k\ne0$ there is a single carry $c$ for which, simultaneously for every $j\le J$, each of
\[
 (c_k(i),b_i,b_{i+k})=(c,0,0),\qquad
 (c_k(i),b_i,b_{i+k})=(c,e_j,0)
\]
occurs for at least $\eta_j N/96$ indices $i$.
To see this, independently at each $i\in I$ give $b_i$ value $e_j$ with probability $\eta_j$ for $1\le j\le J$, and zero with the remaining probability, at least $1/2$.
For fixed $k$ at least half of the indices in $I$ have the same carry.
From their pairs $(i,i+k)$ we can greedily select $M\ge N/24$ disjoint pairs, since each choice removes at most three candidate pairs including itself.
For either pattern and fixed $j$ the success indicators on these pairs are independent, each with probability at least $p=\eta_j/2$.
If $Z$ counts successes, then
\[
 \Pr(Z<pM/2)\le e^{pM/2}\mathbb E e^{-Z}
 \le \exp\bigl(-(1/2-e^{-1})pM\bigr).
\]
As $J$ is fixed before $N$ is chosen, the sum of these bounds over at most $2JN$ requirements is less than one for $N$ sufficiently large.
Fix a successful labeling at each stage.

If $g\in H_n\setminus H_{n-1}$ and $v$ depends only on $X_{n-1}$, the two patterns give translations by $a=u+c$ and $a+e_j$ of the prefix.
It follows that for every $j\le J$,
\[
 \begin{aligned}
 \|v\circ T^g-v\|_2^2
 &\ge \frac{\eta_j}{96}
 \left(\|v\circ T^a-v\|_2^2+\|v\circ T^{a+e_j}-v\|_2^2\right)\\
 &\ge \frac{\eta_j}{192}\|v\circ T^{e_j}-v\|_2^2 .
 \end{aligned}
\]
Along an escaping sequence the layer index $n$ tends to infinity.
Apply the inequality to the conditional expectations of a rigid vector on $X_{n-1}$.
These converge in $L^2$ to the vector, so for each fixed $j$ it is invariant under $e_j$.
The generators exhaust a generating set of $H$ and the action is ergodic.
This proves the proposition.
\end{proof}

\end{document}